\documentclass[11pt,leqno]{amsart}
\PassOptionsToPackage{dvipsnames}{xcolor}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\usepackage{needspace,float,mathrsfs,xurl}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.1em}
\renewcommand{\arraystretch}{1.12}
\allowdisplaybreaks[1]

\colorlet{dark}{Ink}\colorlet{teal}{Teal}\colorlet{rust}{Rust}
\colorlet{blue}{Blue}\colorlet{mist}{PaleTeal}\colorlet{muted}{Ink!77}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\capacity}{Cap}
\DeclareMathOperator{\Ree}{Re}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\N}{\mathcal N}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\cx}{\le_{\mathrm{cx}}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\numberwithin{equation}{section}
\hypersetup{pdftitle={The norm and determinant conjectures of Bhatia, Jain and Lim, the power mean conjecture of Bhatia, Lim and Yamazaki, and sharp inequalities for Karcher means},bookmarksdepth=2}
\title[Norm and determinant conjectures for matrix means]{The norm and determinant conjectures of Bhatia, Jain and Lim, the power mean conjecture of Bhatia, Lim and Yamazaki, and sharp inequalities for Karcher means}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
We prove the unitarily invariant norm conjectures of Bhatia, Lim and Yamazaki and of Bhatia, Jain and Lim, together with the latter authors' several-variable determinant conjecture. Let $P_t$ be the Lim--P\'alfia power mean of positive definite matrices $A_i$ with probability weights $w_i$, let $Q_t=(\sum_iw_i A_i^t)^{1/t}$ and let $\Omega$ be the Wasserstein mean. For every $0<t\le1$ we prove
\[
 \lambda(P_t^t)\prec_w\lambda(Q_t^t),\qquad
 \lambda(Q_{1/2})\prec_w\lambda(\Omega),\qquad
 \det\Omega\le\det Q_{1/2}.
\]
The first comparison holds on each leading spectral subspace of $P_t$. For the last two, one doubly stochastic matrix $C$ gives both bounds, entry by entry,
\[
 C\lambda(\Omega)^{1/2}\le\lambda(Q_{1/2})^{1/2}
 \le\bigl(C\lambda(\Omega)\bigr)^{1/2}.
\]
Thus every product of the smallest eigenvalues increases from $\Omega$ to $Q_{1/2}$. The norm and product bounds extend to $R_{\alpha,z}$ and $Q_{1-\alpha}$ for $0<\alpha\le z<1$. We classify the positive trace exponents. In the excluded ranges no dimension-independent constant suffices. We prove an Ando--Hiai inequality for all Ky Fan sums.

For the Karcher mean $\Lambda_p$ we find the largest $\Gamma(p)$ in
\[
 \Tr\sqrt{\textstyle\sum_i A_i+\Gamma(p)\Lambda_p(A)}\le\textstyle\sum_i\Tr\sqrt{A_i}.
\]
It is $n(n-1)$ for equal weights. The same sharp bound holds for every unitarily invariant norm after every rectangular congruence. In any von Neumann algebra we obtain positive block completions with sharp coefficient given by polynomial capacity and a covariance bound from the graph Laplacian.
\end{abstract}
\maketitle
{\small\linespread{.96}\selectfont\tableofcontents}
\clearpage
\section*{Table of results}
\renewcommand{\arraystretch}{1.17}
{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.49\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Result}\hfill\textbf{Proof}\\
\midrule
\endfirsthead
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Result}\hfill\textbf{Proof}\\
\midrule
\endhead
$A_i>0$, probability weights $w$, $0<t\le1$ & $\lambda(P_t^t)\prec_w\lambda(Q_t^t)$ on the full interval, with comparison on the leading subspaces of $P_t$ and a trace equality criterion & \hyperref[thm:BLY]{\ref*{thm:BLY}}\hfill\hyperref[proof:thm:BLY]{p.~\pageref*{proof:thm:BLY}}\\
$A_i>0$, probability weights $w$ & $\lambda(Q_{1/2})\prec_w\lambda(\Omega)$ and $\det\Omega\le\det Q_{1/2}$. One matrix compares both ends of the spectra & \hyperref[thm:BJL]{\ref*{thm:BJL}}\hfill\hyperref[proof:thm:BJL]{p.~\pageref*{proof:thm:BJL}}\\
Trace powers $q>0$, $0<t<1$ & $\Tr P_t^q\le\Tr Q_t^q$ iff $q\ge t$ universally. $\Tr\Omega^q\le\Tr Q_{1/2}^q$ iff $q\le1/2$, and the reverse iff $q\ge1$ & \hyperref[thm:thresholds]{\ref*{thm:thresholds}}\hfill\hyperref[proof:thm:thresholds]{p.~\pageref*{proof:thm:thresholds}}\newline \hyperref[fig:exponents]{figure}\\
$F_i\ge0$, $\sum_i F_i=1$, $X\ge0$ & A rank-one decomposition of $\sum_i(F_iXF_i)^{1/2}$ gives bounds by arithmetic and quadratic means & \hyperref[thm:frame]{\ref*{thm:frame}}\hfill\hyperref[proof:thm:frame]{p.~\pageref*{proof:thm:frame}}\\
$0<\alpha\le z<1$, right mean $R_{\alpha,z}$ for the $\alpha$--$z$ Bures--Wasserstein divergence & $\lambda(Q_{1-\alpha})\prec_w\lambda(R_{\alpha,z})$. All products of the smallest eigenvalues increase from $R_{\alpha,z}$ to $Q_{1-\alpha}$ & \hyperref[thm:right]{\ref*{thm:right}}\hfill\hyperref[proof:thm:right]{p.~\pageref*{proof:thm:right}}\newline\hyperref[cor:sharp-right]{sharp exponents}\newline\hyperref[cor:homogeneous]{power means}\\
Operator concave $\Phi\ge0$ of degree $s\in(0,1]$ with $\Phi(1)=1$ and $\Tr D\Phi(1)[K]=s\Tr K$ & $\lambda(\Phi(Y))^{1/s}\prec_w\lambda(Y)$ & \hyperref[thm:tangent]{\ref*{thm:tangent}}\hfill\hyperref[proof:thm:tangent]{p.~\pageref*{proof:thm:tangent}}\\
$0<t\le1$, $r\ge1$ & $\lambda(P_{t/r}(w;A^r))\prec_w\lambda(P_t(w;A))^r$, a majorization form of the Ando--Hiai inequality & \hyperref[thm:step]{\ref*{thm:step}}\hfill\hyperref[proof:thm:step]{p.~\pageref*{proof:thm:step}}\\
Compact positive operators & The comparison with powers $t$ and its norm consequence for symmetric norming functions & \hyperref[thm:compact]{\ref*{thm:compact}}\hfill\hyperref[proof:thm:compact]{p.~\pageref*{proof:thm:compact}}\\
$X=\sum_iX\#A_i$ & Explicit positive block matrix with diagonal $A_i$, block sum $X$ and $\lambda(X)^{1/2}\prec_w\lambda(\sum_i\sqrt{A_i})$ & \hyperref[thm:canonical]{\ref*{thm:canonical}}\hfill\hyperref[proof:thm:canonical]{p.~\pageref*{proof:thm:canonical}}\\
\midrule
PSD matrices, arbitrary probability vector $p$ & Sharp square-root inequality for the Karcher mean, every rectangular congruence, all Ky Fan and unitarily invariant norms & \hyperref[thm:root]{\ref*{thm:root}}\hfill\hyperref[proof:thm:root]{p.~\pageref*{proof:thm:root}}\\
Arbitrary von Neumann algebra, prescribed edge weights, independent target weights $p$ & Positive block completion with sharp polynomial-capacity coefficient & \hyperref[thm:master]{\ref*{thm:master}}\hfill\hyperref[proof:thm:master]{p.~\pageref*{proof:thm:master}}\\
Equal weights, complete graph & Full correction $n\Lambda$ at the optimal budget $n/(n-1)$; complete frontier & \hyperref[thm:frontier]{\ref*{thm:frontier}}\hfill\hyperref[proof:thm:frontier]{p.~\pageref*{proof:thm:frontier}}\\
Prescribed graph and a feasible degree distribution & Full coefficient $e^{H(p)}$, graph zeros, and normalized-Laplacian budget & \hyperref[thm:graph]{\ref*{thm:graph}}\hfill\hyperref[proof:thm:graph]{p.~\pageref*{proof:thm:graph}}\\
Bipartite graph & Coefficient $e^{H(p)}\min\{1,\beta-1\}$ under block budget $\beta$ & \hyperref[thm:bipartite]{\ref*{thm:bipartite}}\hfill\hyperref[proof:thm:bipartite]{p.~\pageref*{proof:thm:bipartite}}\\
Unital C*-algebra, invertible inputs & Internal approximate witnesses with prescribed diagonal, graph zeros, and spectral bound & \hyperref[thm:cstar]{\ref*{thm:cstar}}\hfill\hyperref[proof:thm:cstar]{p.~\pageref*{proof:thm:cstar}}\\
Integrable spherical generator in a sufficient ambient dimension & One coupling with all the resulting linear-image convex-order bounds & \hyperref[thm:spherical]{\ref*{thm:spherical}}\hfill\hyperref[proof:thm:spherical]{p.~\pageref*{proof:thm:spherical}}\\
\bottomrule
\end{longtable}}
\renewcommand{\arraystretch}{1}

\section{Norms, determinants and matrix means}
\label{sec:introduction}

\subsection{Three means of positive definite matrices}

For positive numbers the power mean of order $1/2$ is the square of the average square root. For matrices the same scalar formula has three natural extensions. They agree on commuting inputs. In general even their largest eigenvalues can differ, and the comparison depends on which end of the spectrum we examine. Figure~\ref{fig:means} shows the effect on three ellipses.

Let $A=(A_1,\dots,A_n)$ be positive definite matrices of the same size, let $w=(w_1,\dots,w_n)$ be a probability vector with positive entries, and write
\[
 A\#_tB=A^{1/2}\bigl(A^{-1/2}BA^{-1/2}\bigr)^tA^{1/2},\qquad A\#B=A\#_{1/2}B .
\]
We compare three means. For $0<t\le1$,
\begin{equation}
\renewcommand{\arraystretch}{1.35}
\begin{array}{ll}
 P_t(w;A)=X: & X=\sum_iw_i\,X\#_tA_i\quad\text{(the power mean of Lim and P\'alfia \cite{LimPalfia})},\\
 Q_t(w;A)=\bigl(\sum_iw_iA_i^t\bigr)^{1/t}, & \\
 \Omega(w;A)=X: & X=\sum_iw_i\bigl(X^{1/2}A_iX^{1/2}\bigr)^{1/2}\quad\text{(the Wasserstein mean \cite{AguehCarlier,BJLdistance})}.
\end{array}
\label{eq:means}
\end{equation}
Both equations have a unique positive definite solution. If the $A_i$ commute, then $P_t=Q_t$ and $\Omega=Q_{1/2}$. In general $P_t$ is monotone in the $A_i$ and covariant under congruences, while $Q_t$ has neither property unless $t=1$. The Wasserstein mean is the covariance matrix of the barycentre of the Gaussian laws $N(0,A_i)$. The Karcher mean $\Lambda_w(A)$ is the unique positive definite solution $G$ of
\begin{equation}
 \sum_iw_i\log\bigl(G^{-1/2}A_iG^{-1/2}\bigr)=0 .
 \label{eq:karcher}
\end{equation}
The means $P_t$ increase with $t$ and decrease to $\Lambda_w$ as $t\downarrow0$ \cite{LimPalfia}.

For nonnegative vectors, $x\prec_wy$ means that $\sum_{j\le k}x_j^\downarrow\le\sum_{j\le k}y_j^\downarrow$ for every $k$, where the arrow denotes decreasing order. Let $\lambda(M)$ be the vector of eigenvalues of a positive semidefinite matrix $M$, and let functions act on such vectors entrywise. By Ky Fan's theorem $\lambda(M)\prec_w\lambda(N)$ holds if and only if $|\!|\!|M|\!|\!|\le|\!|\!|N|\!|\!|$ for every unitarily invariant norm.

\begin{theorem}[The conjecture of Bhatia, Lim and Yamazaki]\label{thm:BLY}
For all positive definite $A_1,\dots,A_n$, all weights $w$ and $0<t\le1$,
\begin{equation}
 \boxed{\quad\lambda\bigl(P_t(w;A)\bigr)\prec_w\lambda\Bigl(\bigl(\textstyle\sum_iw_iA_i^t\bigr)^{1/t}\Bigr).\quad}
 \label{eq:BLY}
\end{equation}
In fact, for $X=P_t(w;A)$ and every projection $E$ onto $k$ leading eigenvectors of $X$,
\begin{equation}\label{eq:local-P}
 \boxed{\quad \sum_{j=1}^k\lambda_j(X)^t\le
 \Tr\Bigl(E\sum_iw_iA_i^t\Bigr)\le\sum_{j=1}^k\lambda_j(Q_t)^t .\quad}
\end{equation}
For $0<t<1$, equality at $k=d$ in dimension $d$ holds if and only if $X$ commutes with each positively weighted input.
\end{theorem}

The norm comparison \eqref{eq:BLY} was conjectured in \cite{BLY}, see also \cite[(49)]{BJL} and \cite{DDF}. It was known for the trace norm \cite{BLY}, for the operator norm \cite{LimYamazaki} and for all Schatten $p$-norms \cite{DDF}. For two matrices and $t=\frac12$, where it says
\[
 |\!|\!|A+B+2(A\#B)|\!|\!|\le|\!|\!|(A^{1/2}+B^{1/2})^2|\!|\!|,
\]
it was proved for all unitarily invariant norms by Vuong, Nguyen and Dinh \cite{VND}.

\begin{theorem}[The two conjectures of Bhatia, Jain and Lim]\label{thm:BJL}
For all positive definite $A_1,\dots,A_n$ and all weights $w$,
\begin{equation}
 \boxed{\quad\lambda\Bigl(\bigl(\textstyle\sum_iw_iA_i^{1/2}\bigr)^2\Bigr)\prec_w\lambda\bigl(\Omega(w;A)\bigr).\quad}
 \label{eq:BJL}
\end{equation}
More precisely, put $x=\lambda(\Omega)$ and $y=\lambda(Q_{1/2})^{1/2}$, in decreasing order. There is a doubly stochastic matrix $C$ such that
\begin{equation}\label{eq:double}
 \boxed{\qquad C\sqrt x\le y\le\sqrt{Cx}\qquad}
\end{equation}
entry by entry. Consequently, for each $k=1,\ldots,d$,
\begin{equation}\label{eq:bottom}
 \sum_{j=d-k+1}^d\sqrt{x_j}\le\sum_{j=d-k+1}^d y_j,\qquad
 \prod_{j=d-k+1}^d x_j\le\prod_{j=d-k+1}^d y_j^2 .
\end{equation}
In particular $\det\Omega\le\det Q_{1/2}$. Equality of determinants, equality of traces in \eqref{eq:BJL}, and commutation of $\Omega$ with every positively weighted $A_i$ are equivalent. In that case $Q_{1/2}=\Omega$.
\end{theorem}

Equation~\eqref{eq:BJL} is \cite[Conjecture~1]{BJL}. The determinant inequality is the conjecture following \cite[(46)]{BJL}, where the two-input equal-weight case is credited to Audenaert~\cite{Audenaert}. The norm inequality was proved in \cite{BJL} for the trace norm and the operator norm, and for two matrices in the Hilbert--Schmidt norm. Theorem~\ref{thm:right} extends \eqref{eq:BJL} and \eqref{eq:bottom} to the right means of the $\alpha$--$z$ Bures--Wasserstein divergences for $0<\alpha\le z<1$. This includes the sandwiched quasi-relative entropies of all orders in $(0,1)$.

Together these results give
\begin{equation}
 \lambda(\Lambda_w)\prec_w\lambda(P_t)\prec_w\lambda(P_{1/2})\prec_w\lambda(Q_{1/2})\prec_w\lambda(\Omega)\qquad(0<t\le\tfrac12),
 \label{eq:chain}
\end{equation}
illustrated at $t=1/2$ in Figure~\ref{fig:means}(a) and (b). The determinants in panel (a) decrease from $0.80$ to $0.74$ to $0.43$, which rules out weak log-majorization in the direction of either norm inequality. For $\Omega$ and $Q_{1/2}$ the reverse determinant comparison is universal by \eqref{eq:bottom}. Theorem~\ref{thm:thresholds} gives the optimal trace powers for both comparisons. For the right means, Corollary~\ref{cor:sharp-right} shows that the lower trace comparison holds precisely up to $1-\alpha$ and the upper one from $1$ onwards. Tensor powers rule out every dimension-independent constant in the excluded ranges.

For a symbolic example take $A_\pm=\left(\begin{smallmatrix}5&\pm3\\\pm3&2\end{smallmatrix}\right)$ with equal weights. Their square roots have diagonal $(2,1)$ and off-diagonal entries $\pm1$. Their geometric mean is $\diag(5,2)/\sqrt{10}$ by the Riccati equation. Thus $Q_{1/2}=\diag(4,1)$ and Theorem~\ref{thm:canonical}(iii) gives
\[
 \det P_{1/2}=(11+2\sqrt{10})/4>4=\det Q_{1/2}>\det\Omega.
\]
The last inequality is strict because $Q_{1/2}$ does not commute with $A_+$.

\begin{figure}[!t]
\centering
\input{fig_means.tex}
\caption{(a) Three positive definite matrices $A_i$, drawn as the images of the unit disc, and three of their means for equal weights. The semi-axes of an ellipse are the eigenvalues. The longest semi-axis and the sum of the semi-axes increase from $P_{1/2}$ to $Q_{1/2}$ to $\Omega$, while the ellipses are not nested. (b) The Ky Fan sums $\sum_{j\le k}\lambda_j$ for the means of three $6\times6$ matrices, normalized by $\Tr\Omega$; these curves are nested, which is the chain \eqref{eq:chain}. (c) The principle behind the proofs. An operator concave map $\Phi$ of degree $s$ with $\Phi(1)=1$ lies below its tangent at the identity, and by homogeneity below all rescaled tangents. In one variable these are the lines $(1-s)c^s+sc^{s-1}x$, and their envelope is $x^s$. In the matrix case the variable $x$ becomes $\langle v,D(Y)v\rangle$ for a doubly stochastic map $D$.}
\label{fig:means}
\end{figure}

\subsection{The tangent principle}

Three arguments will be useful. The spectral projections of $P_t$ let us keep the power $t$ in \eqref{eq:local-P}. A decomposition of the identity gives both sides of \eqref{eq:double}. To compare whole families of means we use a derivative at the identity, as in Figure~\ref{fig:means}(c). Write $D\Phi(1)$ for the derivative at the identity matrix.

\begin{theorem}[Tangent principle]\label{thm:tangent}
Let $0<s\le1$, and let $\Phi$ map positive definite matrices to positive semidefinite matrices of the same size. Suppose that $\Phi$ is operator concave, that $\Phi(cY)=c^s\Phi(Y)$ for $c>0$, that $\Phi(1)=1$, and that $\Phi$ is differentiable at $1$ with
\begin{equation}
 \Tr D\Phi(1)[K]=s\Tr K\qquad\text{for every Hermitian }K.
 \label{eq:trace-condition}
\end{equation}
Then $\lambda(\Phi(Y))^{1/s}\prec_w\lambda(Y)$ for every positive definite $Y$.
\end{theorem}
\phantomsection\label{proof:thm:tangent}
\begin{proof}
Let $L=D\Phi(1)$. Differentiating $\Phi(c1)=c^s1$ gives $L(1)=s1$. By concavity $\Phi$ lies below its tangent,
\begin{equation}
 \Phi(Y)\le1+L(Y-1)=(1-s)1+L(Y).
 \label{eq:tangent}
\end{equation}
Put $Y=cK$ with $K>0$, divide by $c$ and let $c\to\infty$. Since $\Phi\ge0$, this gives $L(K)\ge0$. Hence $D=s^{-1}L$ is positive, unital and trace preserving, that is, doubly stochastic.

Homogeneity turns one tangent into a family. Applying \eqref{eq:tangent} to $Y/c$,
\[
 \Phi(Y)=c^s\Phi(Y/c)\le(1-s)c^s1+sc^{s-1}D(Y)\qquad(c>0).
\]
For a unit vector $v$ choose $c=\langle v,D(Y)v\rangle$, which is positive. The quadratic form of the right side at $v$ then equals $c^s$, so
\begin{equation}
 \langle v,\Phi(Y)v\rangle\le\langle v,D(Y)v\rangle^s .
 \label{eq:envelope}
\end{equation}
Let $v_1,\dots,v_k$ be orthonormal eigenvectors of $\Phi(Y)$ for its $k$ largest eigenvalues. By \eqref{eq:envelope} and Ky Fan's maximum principle,
\[
 \sum_{j\le k}\lambda_j(\Phi(Y))^{1/s}\le\sum_{j\le k}\langle v_j,D(Y)v_j\rangle\le\sum_{j\le k}\lambda_j(D(Y))\le\sum_{j\le k}\lambda_j(Y).
\]
The last inequality holds for every doubly stochastic map: if $\pi$ is the spectral projection of $D(Y)$ for its $k$ largest eigenvalues, the left side is $\Tr(D^*(\pi)Y)$ with $0\le D^*(\pi)\le1$ and $\Tr D^*(\pi)=k$.
\end{proof}

For $s=1$ the conclusion also follows from the nonlinear pinching lemma \cite[Lemma~4.1]{VND} once the inequality $\Tr\Phi(Y)\le\Tr Y$ is known, and \eqref{eq:tangent} is a way to prove that inequality.

It remains to find the map. The decisive choice is the matrix from which the comparison is viewed. For the Wasserstein mean it is $\Omega$ itself:
\begin{equation}
 F_i=w_i\,(\Omega^{-1}\#A_i),\qquad\sum_iF_i=1,\qquad
 \sum_iw_iA_i^{1/2}=\Phi(\Omega),\qquad\Phi(W)=\sum_i(F_iWF_i)^{1/2}.
 \label{eq:map-wasserstein}
\end{equation}
For the power mean with $t=\frac12$ it is $Y=\sum_iw_iA_i^{1/2}$:
\begin{equation}
 G_i=Y^{-1/2}A_i^{1/2}Y^{-1/2},\qquad\sum_iw_iG_i=1,\qquad
 P_{1/2}(w;A)=Y^{1/2}\,\Phi(Y)\,Y^{1/2},
 \label{eq:map-power}
\end{equation}
with $\Phi(W)=P_{1/2}(w;G_1WG_1,\dots,G_nWG_n)$. In both cases $\Phi(1)=1$, although neither the $F_i$ nor the $G_i$ need to commute. The tangent argument proves the upper bound in \eqref{eq:BJL} directly. The same choice of variables gives a comparison between $P_t(A)$ and $P_{t/r}(A^r)$, first for $r\le2$ and then for every $r\ge1$ by iteration (Section~\ref{sec:power}).

\subsection{Positive block matrices and the Karcher mean}
\label{sec:intro-blocks}

For $t=\frac12$ and equal weights Theorem~\ref{thm:BLY} has a second reading. Let $X$ be the positive definite solution of $X=\sum_iX\#A_i$, so that $X=n^2P_{1/2}(A)$, and put
\begin{equation}
 Z_{ij}=(X\#A_i)\,X^{-1}(X\#A_j),\qquad 1\le i,j\le n .
 \label{eq:canonical-intro}
\end{equation}
The block matrix $Z=(Z_{ij})$ is positive semidefinite, its diagonal blocks are $A_1,\dots,A_n$, its blocks add up to $X$, and $|\!|\!|\sqrt X|\!|\!|\le|\!|\!|\sum_i\sqrt{A_i}|\!|\!|$ for every unitarily invariant norm (Theorem~\ref{thm:canonical}).

The second part of the paper, Sections~\ref{sec:karcher} to \ref{sec:probability}, asks how large the block sum of a positive completion of $\operatorname{diag}(A_1,\dots,A_n)$ can be made in the direction of a Karcher mean. For a probability vector $p$ the answer is a sharp constant $\Gamma(p)$, given by \eqref{eq:Gamma-intro}, with $\Gamma(p)=n(n-1)$ for equal weights. There is always a completion whose block sum is at least $\sum_iA_i+\Gamma(p)\Lambda_p(A)$, and therefore
\begin{equation}
 \Bigl|\!\Bigl|\!\Bigl|\Bigl(\sum_iA_i+\Gamma(p)\Lambda_p(A)\Bigr)^{1/2}\Bigr|\!\Bigr|\!\Bigr|\le\sum_i\bigl|\!\bigl|\!\bigl|\sqrt{A_i}\bigr|\!\bigr|\!\bigr|
 \label{eq:intro-norms}
\end{equation}
for every unitarily invariant norm, and after every rectangular congruence. The norms have to stay inside the sum: Proposition~\ref{prop:norm-position} shows that $|\!|\!|\sum_i\sqrt{A_i}|\!|\!|$ is too small for some weights. Whether it suffices for equal weights is the question that closes the paper.

\section{Majorization and power means}
\label{sec:prelim}

\subsection{Majorization}

We use the following standard facts for positive semidefinite matrices \cite{Bhatia}.
\begin{enumerate}[label=(M\arabic*),leftmargin=*]
\item\label{M1} $\sum_{j\le k}\lambda_j(M)$ is the maximum of $\sum_{j\le k}\langle v_j,Mv_j\rangle$ over orthonormal systems.
\item\label{M2} If $x\prec_wy$ and $\varphi$ is convex and nondecreasing on $[0,\infty)$, then $\varphi(x)\prec_w\varphi(y)$, with $\varphi$ applied to the entries.
\item\label{M3} $\prod_{j\le k}\lambda_j(M^{1/2}NM^{1/2})\le\prod_{j\le k}\lambda_j(M)\lambda_j(N)$ (Horn). Consequently, for every $q>0$,
\[
 \sum_{j\le k}\lambda_j(M^{1/2}NM^{1/2})^q\le\sum_{j\le k}\lambda_j(M)^q\lambda_j(N)^q .
\]
\end{enumerate}
We also use that $x\mapsto x^q$ is operator monotone and operator concave for $0<q\le1$, and the identity
\begin{equation}
 (M^*M)^r=M^*(MM^*)^{r-1}M\qquad(r\ge1).
 \label{eq:polar-power}
\end{equation}
If $f$ is differentiable and $h$ is a function on the spectrum of $G>0$, then
\begin{equation}
 \Tr\bigl(h(G)\,Df(G)[K]\bigr)=\Tr\bigl(h(G)f'(G)K\bigr),
 \label{eq:trace-derivative}
\end{equation}
since in an eigenbasis of $G$ the derivative $Df(G)$ multiplies the diagonal entries of $K$ by $f'$.

\subsection{Power means}

Fix $0<t\le1$ and put $f_A(X)=\sum_iw_iX\#_tA_i$. The map $f_A$ is monotone, and it contracts the Thompson metric $\|\log X^{-1/2}YX^{-1/2}\|$ by the factor $1-t$. So $P_t(w;A)$ is its unique fixed point, and the iterates $f_A^k(X)$ converge to $P_t(w;A)$ for every $X>0$. This gives a comparison principle:
\begin{equation}
 Z\le f_A(Z)\ \Longrightarrow\ Z\le P_t(w;A).
 \label{eq:subsolution}
\end{equation}

\begin{lemma}[Lim--P\'alfia]\label{lem:power-properties}
The mean $P_t(w;A)$ is homogeneous, monotone and jointly concave in $A$, and $P_t(w;SAS^*)=SP_t(w;A)S^*$ for every invertible $S$. It respects direct sums, and $P_t(w;A)=Q_t(w;A)$ if the $A_i$ commute.
\end{lemma}
\begin{proof}
Homogeneity, covariance, direct sums and the commuting case are immediate from the equation and uniqueness. If $A_i\le B_i$, then $Z=P_t(w;A)$ satisfies $Z=f_A(Z)\le f_B(Z)$, and \eqref{eq:subsolution} applies. If $Z_0=P_t(w;A)$, $Z_1=P_t(w;B)$ and $Z=(1-u)Z_0+uZ_1$, joint concavity of $\#_t$ gives $f_{(1-u)A+uB}(Z)\ge(1-u)f_A(Z_0)+uf_B(Z_1)=Z$, and \eqref{eq:subsolution} gives $P_t(w;(1-u)A+uB)\ge Z$.
\end{proof}

\subsection{The Araki--Lieb--Thirring inequality on a leading subspace}\label{sec:local}

The equation for $X=P_t$ gives an average of powers in coordinates in which $X$ becomes the identity. We need to move $X$ back inside each power while retaining the same leading subspace. The order reversal of $s^{t-1}$ makes this possible. First we vary the large eigenvalues together, then we fix them and lower the remaining eigenvalues.

\begin{lemma}\label{lem:local}
Let $X,G>0$, $0<t<1$, $B=X^{1/2}GX^{1/2}$, and let $E$ project onto any $k$ leading eigenvectors of $X$. Then
\[
 \Tr(EB^t)\ \ge\ \Tr(EX^t G^t).
\]
At $E=1$ equality holds precisely when $XG=GX$.
\end{lemma}
\begin{proof}
Set $L(Z)=G^{1/2}(G^{1/2}ZG^{1/2})^{t-1}G^{1/2}$. This is order reversing. The polar decomposition gives
\[
 (Z^{1/2}GZ^{1/2})^t=Z^{1/2}L(Z)Z^{1/2},\qquad L(s1)=s^{t-1}G^t.
\]
To see the full trace comparison and its equality case directly, replace each eigenvalue $x_j$ of $X$ by $\min(x_j,s)$, obtaining $Z_s$. Away from the eigenvalues its derivative is the spectral projection $E_s=\mathbf1_{(s,\infty)}(X)$. By \eqref{eq:trace-derivative},
\[
 \frac d{ds}\left[\Tr(G^{1/2}Z_sG^{1/2})^t-\Tr(Z_s^tG^t)\right]
 =t\Tr E_s[L(Z_s)-L(s1)]\ge0 .
\]
The difference starts at zero and the first trace ends at $\Tr B^t$.
If the difference stays zero, use
$x^{t-1}=(\sin\pi t/\pi)\int_0^\infty u^{t-1}(x+u)^{-1}du$.
Each resolvent difference is positive, so for every $u>0$ it annihilates $G^{1/2}E_s$. Multiplying by $u^2$ and taking $u\to\infty$ gives
$(s1-Z_s)GE_s=0$. Thus every spectral cut of $X$ reduces $G$. Commutation plainly suffices.

Now raise each eigenvalue below $c=x_k$ to $c$, obtaining $Z$. Since $X\le Z$, $L(X)\ge L(Z)$ and $EX=EZ$, so the leading trace can only decrease under this replacement. On the complementary space, $Z=c1$ and $L(Z)\le L(c1)$. Consequently
\[
\begin{aligned}
 \Tr(EB^t)&\ge\Tr(EZL(Z))\\
 &=\Tr(ZL(Z))-\Tr((1-E)ZL(Z))\\
 &\ge\Tr(Z^tG^t)-c^t\Tr((1-E)G^t)=\Tr(EX^tG^t).
\end{aligned}
\]
The last inequality uses the full trace comparison just proved, at $Z$.
\end{proof}

\phantomsection\label{proof:thm:BLY}
\begin{proof}[Proof of Theorem~\ref{thm:BLY}]
Take $G_i=X^{-1/2}A_iX^{-1/2}$. The fixed point equation is $\sum_iw_iG_i^t=1$. Sum Lemma~\ref{lem:local} with weights $w_i$ to obtain
\[
 \Tr\Bigl(E\sum_iw_iA_i^t\Bigr)\ge
 \Tr\Bigl(EX^t\sum_iw_iG_i^t\Bigr)=\Tr(EX^t).
\]
Ky Fan's principle gives the other half of \eqref{eq:local-P}. The convex power $1/t$ now gives \eqref{eq:BLY} by \ref{M2}. At full trace, each nonnegative difference with positive weight must vanish for equality, and $X$ commutes with $G_i$ if and only if it commutes with $A_i$. The case $t=1$ is immediate.
\end{proof}

In particular $\|P_t\|_q\le\|Q_t\|_q$ for every Schatten exponent $q\ge t$, including the quasi-norm range $t\le q<1$. The inequalities extend to positive semidefinite inputs by decreasing regularization. Indeed $X\ge w_i^{1/t}A_i$ follows for invertible inputs from $1\ge w_i G_i^t$, and $X\le\sum_i w_i A_i$. Thus the limiting $X$ is invertible on the joint support of the positively weighted inputs. There the normalized equation passes to the limit and Lemma~\ref{lem:local} extends to singular $G$ by continuity. On the common kernel both sides vanish. This proves \eqref{eq:local-P} for every leading projection, including cuts through a repeated eigenvalue.

\section{The Wasserstein mean and other barycentres}
\label{sec:tangent}

\subsection{One comparison for both ends of the spectrum}\label{sec:frame}

For $F>0$ the equation $DFD=F^{1/2}XF^{1/2}$ has a unique positive solution. In an eigenvector of $D$ it is a scalar equation for the square of the eigenvalue. The vector on the right, after normalization, therefore contributes a root mean square. When the $F$'s add to the identity these vectors fit together into a decomposition of the identity.

\begin{theorem}[Rank-one representation]\label{thm:frame}
Let $X\ge0$, $F_i\ge0$ and $\sum_iF_i=1$. Write
\[
 Y=\sum_i(F_iXF_i)^{1/2}.
\]
There are unit vectors $u_a$ and coefficients $c_a>0$ such that, with $P_a=u_au_a^*$,
\begin{equation}\label{eq:frame}
 \sum_a c_aP_a=1,\qquad
 Y=\sum_a c_a\sqrt{\langle u_a,Xu_a\rangle}\,P_a.
\end{equation}
For the positive unital trace-preserving map $\mathcal D(Z)=\sum_a c_a\langle u_a,Zu_a\rangle P_a$ one has the operator inequalities
\begin{equation}\label{eq:operator-sandwich}
 \boxed{\qquad \mathcal D(\sqrt X)\ \le\ Y,\qquad
 Y^2\ \le\ \mathcal D(X).\qquad}
\end{equation}
\end{theorem}
\phantomsection\label{proof:thm:frame}
\begin{proof}
On the support of each nonzero $F_i$, diagonalize $D_i=F_i^{-1/2}(F_iXF_i)^{1/2}F_i^{-1/2}$ in an orthonormal basis $v_{ij}$ with eigenvalues $d_{ij}$. For $a=(i,j)$ put $c_a=\|F_i^{1/2}v_{ij}\|^2$ and $u_a=F_i^{1/2}v_{ij}/\sqrt{c_a}$. Then $\sum_j c_aP_a=F_i$ and
\[
 c_a d_{ij}^2
 =\langle v_{ij},D_iF_iD_i v_{ij}\rangle
 =c_a\langle u_a,Xu_a\rangle.
\]
Expanding $F_i^{1/2}D_iF_i^{1/2}$ proves \eqref{eq:frame}. Conversely any such family is realized by taking the $F_i$ to be the individual $c_aP_a$. Scalar Jensen gives the first inequality in \eqref{eq:operator-sandwich}. For the second put $d_a=d_{ij}$ and expand the square
\[
 \mathcal D(X)-Y^2=\sum_a c_a(d_a1-Y)P_a(d_a1-Y)\ge0.\qedhere
\]
\end{proof}

\phantomsection\label{proof:thm:BJL}
\begin{proof}[Proof of Theorem~\ref{thm:BJL}]
Take $X=\Omega$ and $F_i=w_i(X^{-1}\#A_i)$, omitting zero weights. The equation for $\Omega$ gives $\sum_iF_i=1$, and $F_iXF_i=w_i^2A_i$. Thus $Y=Q_{1/2}^{1/2}$. Let $b_j$ and $e_l$ be ordered orthonormal eigenbases of $Y$ and $X$, respectively. Define
\[
 C_{jl}=\sum_a c_a|\langle b_j,u_a\rangle|^2|\langle e_l,u_a\rangle|^2 .
\]
Both row and column sums are one by \eqref{eq:frame}. Reading the two operator inequalities on $b_j$ gives $(C\sqrt x)_j\le y_j$ and $y_j^2\le(Cx)_j$. Summing the latter over the first $k$ rows gives \eqref{eq:BJL}. Summing the former over the last $k$ rows gives the first part of \eqref{eq:bottom}. For the products use $2\log y_j\ge\sum_l C_{jl}\log x_l$ and sum over the same last rows.

If determinants agree, equality must hold in each scalar logarithmic Jensen inequality. Thus $C_{jl}>0$ forces $x_l=y_j^2$. Every $u_a$ has nonzero overlap with some $b_j$, so it lies in a single eigenspace of $X$. Hence $F_i=\sum_j c_{ij}P_{ij}$ commutes with $X$ and so does $A_i$. Conversely that commutation gives $Y=\sqrt X$. If $\Tr Y^2=\Tr X$, every square in the last display of the preceding proof vanishes. Hence $Yu_a=d_a u_a$, so $YF_i=(F_iXF_i)^{1/2}=F_iY$ for each $i$. Squaring and cancelling $F_i$ gives $X=Y^2$ and the same commutation.
\end{proof}

In particular every increasing concave scalar function $f$ satisfies $\Tr f(\sqrt\Omega)\le\Tr f(Q_{1/2}^{1/2})$. For powers this gives $\Tr\Omega^q\le\Tr Q_{1/2}^q$ for $0<q\le1/2$, while \eqref{eq:BJL} gives $\Tr Q_{1/2}^q\le\Tr\Omega^q$ for $q\ge1$. Commutation with the mean allows noncommuting inputs, for instance when the mean is scalar.

\subsection{Sharp exponents for the two comparisons}\label{sec:threshold}
Write $\Tr B^q$ for the $q$-th power sum of the eigenvalues. For $q<1$ it measures small eigenvalues more strongly relative to large ones. The two ends of \eqref{eq:double} put different restrictions on this sum.

The exponent matters when reading the remark following (49) in the arXiv version of~\cite{BJL}. The proof of the Schatten comparison in the \href{https://trunghoamath.wordpress.com/wp-content/uploads/2017/06/p_t_q_t-4-2.pdf}{author manuscript} of~\cite{DDF} treats exponents at least one. The next theorem gives the full range and disproves the extension to all positive exponents mentioned in that remark.

\par\penalty-500
\begin{samepage}
\begin{theorem}[Sharp trace powers]\label{thm:thresholds}
For positive definite inputs and probability weights the following ranges are optimal over all dimensions and tuple sizes.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For $0<t<1$, the inequality $\Tr P_t^q\le\Tr Q_t^q$ holds universally for $q>0$ if and only if $q\ge t$.
\item For $q>0$, the inequality $\Tr\Omega^q\le\Tr Q_{1/2}^q$ holds universally if and only if $q\le1/2$. Its reverse holds universally if and only if $q\ge1$.
\end{enumerate}
For $0<q<t$ in (i) and $1/2<q<1$ in (ii), both strict signs occur for $2\times2$ matrices, even with equal weights.
\end{theorem}
\end{samepage}

\begin{figure}[!htbp]
\centering
\resizebox{.992\linewidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{expblue}{HTML}{164F88}
\definecolor{exporange}{HTML}{AB4815}
\definecolor{expgray}{HTML}{E7EBF0}
\node[anchor=west] at (0,3.20) {\textbf{(a)}\quad Power means\qquad $0<t<1$};
\node[anchor=east] at (15.62,3.20) {Trace exponent $q$};
\fill[expgray] (.52,2.01) rectangle (5.88,2.72);
\fill[expblue!9] (5.88,2.01) rectangle (15.25,2.72);
\node at (3.20,2.37) {Either strict sign};
\node[expblue] at (10.52,2.37) {$\Tr P_t^q\le\Tr Q_t^q$};
\draw[->,semithick] (.52,2.01) --(15.57,2.01) node[right] {$q$};
\draw[expblue,line width=1.55pt] (5.88,2.01)--(15.25,2.01);
\draw (.52,2.01) node[below=2pt] {$0$} (.52,2.01) circle(1.7pt);
\fill[expblue] (5.88,2.01) circle(2.45pt) node[below=2pt] {$t$};
\node[anchor=west] at (0,1.20) {\textbf{(b)}\quad Wasserstein mean and the square of the mean square root};
\fill[exporange!10] (.52,.04) rectangle (5.28,.75);
\fill[expgray] (5.28,.04) rectangle (10.04,.75);
\fill[expblue!9] (10.04,.04) rectangle (15.25,.75);
\node[exporange] at (2.90,.395) {$\Tr\Omega^q\le\Tr Q_{1/2}^q$};
\node at (7.66,.395) {Either strict sign};
\node[expblue] at (12.64,.395) {$\Tr Q_{1/2}^q\le\Tr\Omega^q$};
\draw[->,semithick] (.52,.04)--(15.57,.04) node[right] {$q$};
\draw[exporange,line width=1.55pt] (.52,.04)--(5.28,.04);
\draw[expblue,line width=1.55pt] (10.04,.04)--(15.25,.04);
\draw[fill=white] (.52,.04) circle(1.7pt) node[below=2pt] {$0$};
\fill[exporange] (5.28,.04) circle(2.45pt) node[below=2pt] {$\frac12$};
\fill[expblue] (10.04,.04) circle(2.45pt) node[below=2pt] {$1$};
\end{tikzpicture}}
\caption{The sharp ranges in Theorem~\ref{thm:thresholds}. Each line compares traces of the $q$-th powers. A filled endpoint belongs to the adjoining interval of universal comparison. In the grey intervals two-dimensional positive definite examples give either sign. For the first line $t$ can be any number in $(0,1)$. The second line shows the distinct roles of the arithmetic and quadratic means in \eqref{eq:double}.}
\label{fig:exponents}
\end{figure}

\phantomsection\label{proof:thm:thresholds}
\begin{proof}
The positive assertions follow from \eqref{eq:local-P} and the paragraph after the proof of Theorem~\ref{thm:BJL}. We construct the obstructions by fixing the mean and varying its normalized inputs. We may use singular data in the construction provided we exhibit a continuous perturbation preserving the equation for the mean.

\emph{Power means.}
Put $X=\diag(1,x)$ with $0<x<1$. Take the complementary rank-one projections $E_i$ onto an orthonormal basis whose first vector is $(\sqrt{1-x},\sqrt{x})^{\mathsf T}$. Set $G_i^t=2E_i$ and $A_i=X^{1/2}G_iX^{1/2}$ with weights $1/2$. Replacing $2E_i$ by $(1-\epsilon)2E_i+\epsilon1$ gives positive definite inputs with $P_t=X$ for every $\epsilon>0$ small. At the limit, with $a_i=\Tr XE_i$,
\[
 B=\tfrac12\sum_i A_i^t=X^{1/2}\bigl(a_1^{t-1}E_1+a_2^{t-1}E_2\bigr)X^{1/2},
 \qquad a_1=1-x+x^2,\quad a_2=2x-x^2 .
\]
The trace is $a_1^t+a_2^t=1+O(x^t)$ and the determinant is $x(a_1a_2)^{t-1}\sim2^{t-1}x^t$. Hence the large eigenvalue is $1+O(x^t)$ and the small one is asymptotic to $2^{t-1}x^t$. For $0<q<t$,
\[
 \Tr B^{q/t}-\Tr X^q=(2^{(t-1)q/t}-1)x^q+o(x^q)<0
\]
for small $x$. Fixing $x$ before perturbing gives the desired strict inequality.

For the other sign let $F_1,F_2$ be the projections onto the unit vectors $(\sqrt{1-a},\pm\sqrt a)^{\mathsf T}$, each multiplied by $1/(2(1-a))$, with $0<a<1/2$. Take $F_3=1-F_1-F_2$, a positive multiple of the vertical projection. Let $G_i^t=3F_i$ with equal weights, using the same perturbation as above. For $F_i=c_i u_iu_i^*$ the limiting average $B$ is now
\[
 B=X^{1/2}\left(\sum_i\langle u_i,Xu_i\rangle^{t-1}F_i\right)X^{1/2}.
\]
Its first diagonal entry is $(1-a+ax)^{t-1}$, which tends to $(1-a)^{t-1}>1$ as $x\downarrow0$. Since $\Tr X^q\to1$, this gives $\Tr B^{q/t}>\Tr X^q$ for every fixed $q>0$ and sufficiently small $x$.

\emph{Wasserstein means.}
Take $X=\diag(1,0)$ and positive semidefinite $F_i$ summing to $1$. Set $A_i=n^2F_iXF_i$ with equal weights. Replace $X$ by $X+\epsilon1$ and $F_i$ by $(1-\epsilon)F_i+\epsilon1/n$. The Wasserstein mean is the perturbed $X$ because the positive transports are $n$ times the perturbed $F_i$. Thus at the limit we compare $\Tr Y^{2q}$ with $1$ in \eqref{eq:frame}.

First take the orthogonal projections onto the two diagonals of the coordinate square. Then $Y=1/\sqrt2$ times the identity and $\Tr Y^{2q}=2^{1-q}>1$ for $q<1$. Next take the same three $F_i$ as in the preceding paragraph. Now
\[
 Y=\diag\bigl(\sqrt{1-a},a/\sqrt{1-a}\bigr),\qquad
 \Tr Y^{2q}=(1-a)^q+\frac{a^{2q}}{(1-a)^q}=1-qa+o(a)
\]
for every fixed $q>1/2$. These strict signs persist under the perturbations.
\end{proof}

\subsection{A second proof of the norm comparison}

\begin{proof}[Proof of \eqref{eq:BJL} by the tangent inequality]
Put $T_i=\Omega^{-1}\#A_i$. The Riccati equation and the defining equation for the mean give
\[
 T_i\,\Omega\,T_i=A_i,\qquad\sum_iw_iT_i=1,
\]
where we omit zero weights. With $F_i=w_iT_i$ we have $(F_i\Omega F_i)^{1/2}=w_iA_i^{1/2}$, that is,
\begin{equation}
 \sum_iw_iA_i^{1/2}=\Phi(\Omega),\qquad\Phi(W)=\sum_i(F_iWF_i)^{1/2}.
 \label{eq:Phi-wasserstein}
\end{equation}
The map $\Phi$ is operator concave and homogeneous of degree $\frac12$, and $\Phi(1)=\sum_iF_i=1$. By \eqref{eq:trace-derivative} for $f(x)=x^{1/2}$ and $G=F_i^2$,
\[
 \Tr D\Phi(1)[K]=\sum_i\tfrac12\Tr\bigl(F_i^{-1}F_iKF_i\bigr)=\tfrac12\Tr\Bigl(\sum_iF_iK\Bigr)=\tfrac12\Tr K .
\]
Theorem~\ref{thm:tangent} with $s=\frac12$ gives $\lambda(\Phi(\Omega))^2\prec_w\lambda(\Omega)$, which is \eqref{eq:BJL}.
\end{proof}

The doubly stochastic map in this proof is explicit. In an eigenbasis of $F_i$ with eigenvalues $f_1,\dots,f_d$, the derivative of $W\mapsto(F_iWF_i)^{1/2}$ at $1$ multiplies the entry $K_{kl}$ by $f_kf_l/(f_k+f_l)$, half the harmonic mean of $f_k$ and $f_l$.

\subsection{The full family of \texorpdfstring{$\alpha$--$z$}{alpha-z} right means}

For $0<\alpha\le z<1$ let $R_{\alpha,z}(w;A)$ be the positive definite solution $X$ of
\begin{equation}
 X=\sum_iw_i\Bigl(X^{\frac{\alpha}{2z}}A_i^{\frac{1-\alpha}z}X^{\frac{\alpha}{2z}}\Bigr)^z .
 \label{eq:right-mean}
\end{equation}
It is the unique minimizer of $X\mapsto\sum_iw_i\Phi_{\alpha,z}(A_i,X)$ for the $\alpha$--$z$ Bures--Wasserstein divergence \cite{DLVV,JHK}
\[
 \Phi_{\alpha,z}(A,B)=\Tr\bigl((1-\alpha)A+\alpha B\bigr)-\Tr\Bigl(A^{\frac{1-\alpha}{2z}}B^{\frac\alpha z}A^{\frac{1-\alpha}{2z}}\Bigr)^z .
\]
For $\alpha=z$ the last trace is the sandwiched quasi-relative entropy studied in \cite{BJLsandwiched}, and for $\alpha=z=\frac12$ equation \eqref{eq:right-mean} is the equation of the Wasserstein mean. If the $A_i$ commute, then $R_{\alpha,z}(w;A)=\bigl(\sum_iw_iA_i^{1-\alpha}\bigr)^{1/(1-\alpha)}$ for every $z$.

\begin{theorem}[Both spectral comparisons for right means]\label{thm:right}
Let $0<\alpha\le z<1$. For all positive definite $A_1,\dots,A_n$ and all weights $w$,
\begin{equation}
 \lambda\Bigl(\bigl(\textstyle\sum_iw_iA_i^{1-\alpha}\bigr)^{1/(1-\alpha)}\Bigr)\prec_w\lambda\bigl(R_{\alpha,z}(w;A)\bigr).
 \label{eq:right}
\end{equation}
Write $x=\lambda(R_{\alpha,z})$ and $b=\lambda(Q_{1-\alpha})$ in decreasing order. For every $1\le k\le d$ we also have
\begin{equation}\label{eq:right-small}
 \boxed{\qquad
 \sum_{j=d-k+1}^d x_j^{1-\alpha}\le\sum_{j=d-k+1}^d b_j^{1-\alpha},
 \qquad \prod_{j=d-k+1}^d x_j\le\prod_{j=d-k+1}^d b_j .\qquad}
\end{equation}
In particular $\det R_{\alpha,z}\le\det Q_{1-\alpha}$, with equality precisely when $R_{\alpha,z}$ commutes with every positively weighted input.
\end{theorem}

The proof of the lower sums uses the same spectral cut for the whole parameter range. For the upper sums the proof changes at $z=1/2$. The tangent argument above $1/2$ needs a version in which the value of the map at the identity can be a power of $X$.

\begin{lemma}\label{lem:weighted-tangent}
Let $0<s\le1$, and let $\Phi$ be an operator concave map from positive definite matrices to positive semidefinite matrices of the same size, homogeneous of degree $s$ and differentiable at $1$. Suppose that $S=\Phi(1)$ is positive definite and that $\Tr D\Phi(1)[K]=s\Tr(SK)$ for every Hermitian $K$. Then $D=s^{-1}D\Phi(1)$ is a positive map with $D(1)=S=D^*(1)$, and
\[
 \langle v,\Phi(Y)v\rangle\le\langle v,Sv\rangle^{1-s}\,\langle v,D(Y)v\rangle^{s}
\]
for every positive definite $Y$ and every vector $v$.
\end{lemma}
\begin{proof}
Differentiating $\Phi(c1)=c^sS$ gives $D(1)=S$, and the trace condition is $D^*(1)=S$. The tangent inequality at $1$ reads $\Phi(Y)\le(1-s)S+sD(Y)$. As in the proof of Theorem~\ref{thm:tangent}, it implies that $D$ is positive, and applied to $Y/c$ it gives $\Phi(Y)\le(1-s)c^sS+sc^{s-1}D(Y)$ for $c>0$. For $v\ne0$ choose $c=\langle v,D(Y)v\rangle/\langle v,Sv\rangle$.
\end{proof}

\phantomsection\label{proof:thm:right}
\begin{proof}[Proof of Theorem~\ref{thm:right}]
Let $X=R_{\alpha,z}(w;A)$, $\gamma=\alpha/z\in(0,1]$, $Y=X^\gamma$ and $B_i=A_i^{(1-\alpha)/z}$. Put
\[
 G_i=Y^{-1/2}\bigl(Y^{1/2}B_iY^{1/2}\bigr)^zY^{-1/2},\qquad
 S=\sum_iw_iG_i=Y^{-1/2}XY^{-1/2}=X^{1-\gamma}.
\]

\emph{The smallest eigenvalues for every $z$.}
Let $T=\sum_iw_i B_i^z=Q_{1-\alpha}^{1-\alpha}$, and write $x_1\ge\cdots\ge x_d$ for the eigenvalues of $X$. The useful identity here is $G_i=Y^{-1}\#_z B_i$. Fix a rank $k$ and put $a=x_{d-k+1}^\gamma$. We raise the small eigenvalues of $Y$ to $a$, obtaining $Z=\max(Y,a1)$ by spectral calculus. Put $L=ZY^{-1}$ and $G_i'=Z^{-1}\#_z B_i$. Monotonicity gives
\[
 G_i'\le G_i,\qquad a^{1-z}G_i'\le B_i^z .
\]
We need to bound how much trace was lost in making this replacement. With $K_i=Y^{1/2}B_iY^{1/2}$, Lemma~\ref{lem:local} gives
\begin{align*}
 \Tr G_i'&=\Tr Z^{-1}(L^{1/2}K_i L^{1/2})^z\\
 &\ge\Tr Z^{-1} L^z K_i^z
 =\Tr (Y Z^{-1})^{1-z}G_i .
\end{align*}
Indeed $Z^{-1}$ and $L$ have eigenvalues ordered in the same direction in a common basis, so $Z^{-1}$ is a nonnegative linear combination of leading projections of $L$, including the identity. This is why the projection in the lemma matters.

For any rank-$k$ projection $E$, subtract the complementary trace and use $\sum_iw_i G_i=S$ to obtain
\[
\begin{aligned}
 \Tr ET&\ge a^{1-z}\sum_i w_i\bigl(\Tr G_i'-\Tr(1-E)G_i\bigr)\\
 &\ge\Tr\min(Y,a1)^{1-z}S-a^{1-z}\Tr(1-E)S\\
 &\ge\sum_{j=d-k+1}^d x_j^{1-\alpha}.
\end{aligned}
\]
For the last step the complementary trace is at most the sum of the first $d-k$ eigenvalues of $S=X^{1-\gamma}$, and $Y^{1-z}S=X^{1-\alpha}$. Minimizing over $E$ proves \eqref{eq:right-small} for sums. It gives the products too, by applying the increasing concave logarithm to the smallest $k$ entries. Indeed the inequalities for their lower sums imply the inequalities for $\sum_j\min(x_j^{1-\alpha},b)$ for every $b$, by minimizing over the number of terms below $b$. Integrating these comparisons against $db/b^2$ over a common interval from below both minima to infinity gives the logarithmic comparison.

Equality of determinants forces all the truncated sums for $k=d$ to agree by continuity, hence equality of spectra. At $k=d$ we have $Z=a1$, so equality of traces in this lower comparison forces equality in the full trace of Lemma~\ref{lem:local} for each positively weighted term. Thus $L=aY^{-1}$ commutes with $K_i$ and $X$ commutes with $A_i$. Conversely the latter commutation gives $T=X^{1-\alpha}$ directly.

\emph{A change of variables for the upper sums.} By \eqref{eq:polar-power} with $M=G_i^{1/2}Y^{1/2}$ and $r=1/z$,
\[
 Y^{1/2}B_iY^{1/2}=\bigl(Y^{1/2}G_iY^{1/2}\bigr)^{1/z}=Y^{1/2}\,\Psi_i(Y)\,Y^{1/2},\qquad
 \Psi_i(W)=G_i^{1/2}\bigl(G_i^{1/2}WG_i^{1/2}\bigr)^{\frac1z-1}G_i^{1/2}.
\]
Hence $B_i=\Psi_i(Y)$ and
\[
 \sum_iw_iA_i^{1-\alpha}=\sum_iw_iB_i^z=\Phi(Y),\qquad\Phi(W)=\sum_iw_i\Psi_i(W)^z .
\]
\emph{The large eigenvalues for $z\ge1/2$.}
In this range $0<\frac1z-1\le1$ and $z<1$, so the maps $\Psi_i$ and $\Phi$ are operator concave. The degree of $\Phi$ is $1-z$, and $\Phi(1)=\sum_iw_iG_i=S$, because $\Psi_i(1)=G_i^{1/z}$. Two applications of \eqref{eq:trace-derivative} give
\[
 \Tr D\Phi(1)[K]=\sum_iw_i\,z\Tr\bigl(G_i^{1-\frac1z}D\Psi_i(1)[K]\bigr)
 =\sum_iw_i\,z\bigl(\tfrac1z-1\bigr)\Tr(G_iK)=(1-z)\Tr(SK).
\]
So Lemma~\ref{lem:weighted-tangent} applies with $s=1-z$.

\emph{Two sums.} Let $x_1\ge x_2\ge\dots$ be the eigenvalues of $X$, let $v_1,\dots,v_k$ be orthonormal eigenvectors of $\Phi(Y)$ for its $k$ largest eigenvalues, and put $u_j=\langle v_j,Sv_j\rangle$, $d_j=\langle v_j,D(Y)v_j\rangle$. We claim that
\begin{equation}
 \sum_{j\le k}d_j\le\sum_{j\le k}x_j,\qquad\text{and}\qquad\sum_{j\le k}u_j^{\frac1{1-\gamma}}\le\sum_{j\le k}x_j\quad\text{if }\gamma<1 .
 \label{eq:two-sums}
\end{equation}
The second inequality follows from $\langle v,X^{1-\gamma}v\rangle^{1/(1-\gamma)}\le\langle v,Xv\rangle$, which is Jensen's inequality, and \ref{M1}. For the first let $\pi$ be the projection onto the span of the $v_j$ and $R=S^{-1/2}D^*(\pi)S^{-1/2}$. Since $0\le D^*(\pi)\le D^*(1)=S$, we have $0\le R\le1$. As $S^{1/2}YS^{1/2}=X$,
\[
 \sum_{j\le k}d_j=\Tr(D^*(\pi)Y)=\Tr(RX),\qquad
 \Tr(RS)=\Tr D^*(\pi)=\Tr(\pi S)\le\sum_{j\le k}x_j^{1-\gamma}.
\]
Let $r_j\in[0,1]$ be the diagonal entries of $R$ in an eigenbasis of $X$. Writing $x_j=x_j^\gamma x_j^{1-\gamma}$ and comparing $x_j^\gamma$ with $x_k^\gamma$ for $j\le k$ and for $j>k$, we obtain
\[
 \Tr(RX)-\sum_{j\le k}x_j=\sum_{j>k}r_jx_j-\sum_{j\le k}(1-r_j)x_j
 \le x_k^\gamma\Bigl(\sum_jr_jx_j^{1-\gamma}-\sum_{j\le k}x_j^{1-\gamma}\Bigr)\le0 .
\]

\emph{Conclusion.} Put $\theta=\frac{z-\alpha}{1-\alpha}\in[0,1)$, so that $1-\theta=\frac{1-z}{1-\alpha}$ and $\frac z{1-\alpha}=\frac\theta{1-\gamma}$ if $\gamma<1$. By Lemma~\ref{lem:weighted-tangent}, H\"older's inequality and \eqref{eq:two-sums},
\[
 \sum_{j\le k}\lambda_j(\Phi(Y))^{\frac1{1-\alpha}}\le\sum_{j\le k}\bigl(u_j^{\frac1{1-\gamma}}\bigr)^{\theta}d_j^{1-\theta}
 \le\Bigl(\sum_{j\le k}u_j^{\frac1{1-\gamma}}\Bigr)^{\theta}\Bigl(\sum_{j\le k}d_j\Bigr)^{1-\theta}\le\sum_{j\le k}x_j .
\]
For $\gamma=1$ we have $S=1$, $\theta=0$, and the factors with $u_j$ are absent.

\emph{The large eigenvalues for $z<1/2$.}
Here $r=1/z-1>1$, so we can use the leading-subspace lemma with exponent $1/r$ after exchanging the roles of the input and output. For a fixed index omit the subscript and put
\[
 L=G^{1/2}YG^{1/2},\qquad D=G^{-1/2}B^zG^{-1/2},\qquad p=1+1/r=1/(1-z).
\]
The identity $B=\Psi_i(Y)$ for the individual map above, and then \eqref{eq:polar-power} applied to $B=(G^{1/2}DG^{1/2})^{1/z}$, give
\[
 L^r=G^{-1/2}BG^{-1/2}
     =D^{1/2}(D^{1/2}GD^{1/2})^rD^{1/2}.
\]
For $c>0$ take $E=\mathbf1_{(c,\infty)}(D^p)$. Lemma~\ref{lem:local} applied to the last expression gives
\[
 \Tr EL\ge\Tr E D^{1/r} D^{1/2}G D^{1/2}=\Tr E D^p G .
\]
After subtraction of $c\Tr EG$ we get
\begin{equation}\label{eq:positive-tail}
 \Tr G(D^p-c1)_+
 \le \Tr E G^{1/2}(Y-c1)G^{1/2}\le\Tr G(Y-c1)_+ .
\end{equation}
This comparison replaces the tangent bound at precisely the exponents where the map used there loses concavity.

Restore the indices and take $v_j,u_j$ as above, now putting
$d_j=\sum_i w_i\langle v_j,G_i^{1/2}D_i^pG_i^{1/2}v_j\rangle$.
Scalar Jensen applied to the spectral measures of $D_i$ in $G_i^{1/2}v_j$ with total weight $u_j$ gives $\langle v_j,Tv_j\rangle\le u_j^z d_j^{1-z}$. For $c=x_k^\gamma$, \eqref{eq:positive-tail} yields
\[
 \sum_{j\le k}d_j
 \le c\sum_{j\le k}u_j+\Tr S(Y-c1)_+
 \le c\sum_{j\le k}x_j^{1-\gamma}+\sum_{j\le k}x_j^{1-\gamma}(x_j^\gamma-c)
 =\sum_{j\le k}x_j .
\]
Thus \eqref{eq:two-sums} holds again and the same H\"older inequality proves \eqref{eq:right}.
\end{proof}

\begin{corollary}[Optimal exponents for all right means]\label{cor:sharp-right}
Fix $0<\alpha\le z<1$, put $X=R_{\alpha,z}$ and $Q=Q_{1-\alpha}$. For $q>0$,
\[
\begin{array}{ll}
 \Tr X^q\le\Tr Q^q\ \text{for all inputs} &\Longleftrightarrow\quad q\le1-\alpha,\\
 \Tr Q^q\le\Tr X^q\ \text{for all inputs} &\Longleftrightarrow\quad q\ge1 .
\end{array}
\]
For each failed inequality here or in Theorem~\ref{thm:thresholds}, the ratio of its left side to its right side is unbounded, even for equal weights, as the dimension and the number of inputs vary.
\end{corollary}
\phantomsection\label{proof:cor:sharp-right}
\begin{proof}
The positive statements follow by concavity for the lower sums and convexity for the upper sums in Theorem~\ref{thm:right}. For sharpness let $\gamma=\alpha/z$, $h=1-\gamma$, $Y=X^\gamma$ and $S=X^h$ as before. Take any decomposition $S=\sum_i c_i u_i u_i^*$ with unit vectors $u_i$ and $c_i>0$. We can realize the limiting matrix
\begin{equation}\label{eq:sharp-T}
 Q^{1-\alpha}=\sum_i c_i\langle u_i,Yu_i\rangle^{1-z}u_i u_i^*
\end{equation}
while holding $X$ fixed. Indeed take $G_i=(1-\epsilon)n c_i u_i u_i^*+\epsilon S$ with equal weights, then $B_i=\Psi_i(Y)$ as in the preceding proof, and $A_i=B_i^{z/(1-\alpha)}$. This solves \eqref{eq:right-mean} with mean $X$. Letting $\epsilon\downarrow0$ gives \eqref{eq:sharp-T} by the rank-one power formula.

Suppose $q>1-\alpha$. For $h=0$ and $X=\diag(1,x)$ use the three directions and coefficients in the last example of Theorem~\ref{thm:thresholds}. As $x\downarrow0$ the limiting trace $\Tr Q^q$ is
\[
 (1-a)^q+a^{q/(1-\alpha)}(1-a)^{-zq/(1-\alpha)}=1-qa+o(a)
\]
as $a\downarrow0$. For $h>0$, let $X=\diag(1,x)$ and take the two unit vectors proportional to $(1,\pm x^{h/2})$ with equal coefficients $(1+x^h)/2$. Then
\[
 \Tr Q^q=(1+x^{hq/(1-\alpha)})
 \left(\frac{1+x}{1+x^h}\right)^{q(1-z)/(1-\alpha)}
 =1-\frac{q(1-z)}{1-\alpha}x^h+o(x^h).
\]
Both constructions give $\Tr Q^q<\Tr X^q$ for suitable positive definite data.

For $q<1$ take $X=\diag(1-\delta,\delta/N,\dots,\delta/N)$ with $N$ repeated entries and $0<\delta<1$. Apply $S^{1/2}$ to a Fourier orthonormal basis in dimension $N+1$ and normalize, using the squared lengths as $c_i$. All $\langle u_i,Yu_i\rangle$ equal $\Tr X/\Tr S=1/\Tr S$. Put $b=hq/(1-\alpha)$ and $c=q(1-z)/(1-\alpha)$. For fixed $\delta$, \eqref{eq:sharp-T} gives
\[
 \frac{\Tr Q^q}{\Tr X^q}=
 \frac{(1-\delta)^b+N^{1-b}\delta^b}
 {[(1-\delta)^h+N^{1-h}\delta^h]^c[(1-\delta)^q+N^{1-q}\delta^q]}
 \ \longrightarrow\ \delta^{-c}>1 ,
\]
since $h,b,q<1$, $b+c(1-h)=q$. Thus a sufficiently large finite $N$ and a sufficiently small perturbation give a strict violation.

Finally all the means in question commute with forming the family $(A_i\otimes B_j)_{i,j}$ with weights $w_i v_j$, by their equations and uniqueness. Trace powers multiply. Taking tensor powers of any strict counterexample proves the last assertion.
\end{proof}

\begin{corollary}[A comparison of homogeneous means]\label{cor:homogeneous}
Let $B_i=A_i^{(1-\alpha)/z}$, $0<\alpha\le z<1$, and $e=z/(1-\alpha)$. Then
\[
 \lambda(\Lambda_w(B))^e\prec_w\lambda(P_z(w;B))^e
 \prec_w\lambda(Q_{1-\alpha}(w;A))
 \prec_w\lambda(R_{\alpha,z}(w;A)).
\]
The comparison of $P_z^e$ with $R_{\alpha,z}$ fails in general for weak log-majorization.
\end{corollary}
\phantomsection\label{proof:cor:homogeneous}
\begin{proof}
Use $\Lambda_w(B)\le P_z(w;B)$, then apply \eqref{eq:local-P} to $B$ at order $z$ and take the convex power $1/(1-\alpha)$. The last relation is \eqref{eq:right}. At $\alpha=z=1/2$ we have $B=A$ and $e=1$. The pair $A_\pm$ in Section~\ref{sec:introduction} gives $\det P_{1/2}>4>\det R_{1/2,1/2}$.
\end{proof}

This example contradicts the power-mean assertion in Corollary~3.5 of the arXiv version of~\cite{JHK} already when the homogeneities match. The arithmetic-mean assertion there compares $\sum_iw_i A_i^{1-\alpha}$ directly with $R_{\alpha,z}$, which fails even for identical scalar inputs in $(0,1)$. Taking the power $1/(1-\alpha)$ restores homogeneity. The determinant inequality in Theorem~\ref{thm:right} explains why the corresponding uniform comparison is by sums of the largest eigenvalues, with products controlled at the other end.

\section{Power means}
\label{sec:power}

For $r\ge1$ write $A^r=(A_1^r,\dots,A_n^r)$. The Ando--Hiai inequality for power means \cite{LimYamazaki} states that $P_t(w;A)\le1$ implies $P_{t/r}(w;A^r)\le1$. The next theorem is its counterpart for all eigenvalues. For $t=1$ it compares the power mean of order $1/r$ with an arithmetic mean, which is the conjecture of Bhatia, Lim and Yamazaki.

\begin{theorem}\label{thm:step}
Let $A_1,\dots,A_n$ be positive definite, $0<t\le1$ and $r\ge1$. Then
\begin{equation}
 \lambda\bigl(P_{t/r}(w;A^r)\bigr)\prec_w\lambda\bigl(P_t(w;A)\bigr)^r .
 \label{eq:step-all}
\end{equation}
For $1\le r\le2$ the stronger relation holds:
\begin{equation}
 \lambda\bigl(P_{t/r}(w;A^r)\bigr)^{1/r}\prec_w\lambda\bigl(P_t(w;A)\bigr).
 \label{eq:step}
\end{equation}
\end{theorem}

\phantomsection\label{proof:thm:step}
\begin{proof}[Proof of \eqref{eq:step}]
Let $1<r\le2$, $q=t/r$ and $Y=P_t(w;A)$.

\emph{Change of variables.} Put $G_i=Y^{-1/2}A_iY^{-1/2}$. The equation for $Y$ reads $\sum_iw_iG_i^t=1$. By \eqref{eq:polar-power} with $M=G_i^{1/2}Y^{1/2}$,
\begin{equation}
 A_i^r=(Y^{1/2}G_iY^{1/2})^r=Y^{1/2}\,\Psi_i(Y)\,Y^{1/2},\qquad
 \Psi_i(W)=G_i^{1/2}\bigl(G_i^{1/2}WG_i^{1/2}\bigr)^{r-1}G_i^{1/2}.
 \label{eq:Ar}
\end{equation}
Congruence covariance of the power mean gives
\begin{equation}
 P_q(w;A^r)=Y^{1/2}\,\Phi(Y)\,Y^{1/2},\qquad\Phi(W)=P_q\bigl(w;\Psi_1(W),\dots,\Psi_n(W)\bigr).
 \label{eq:Phi-power}
\end{equation}

\emph{The hypotheses of the tangent principle.} Since $0<r-1\le1$, the maps $\Psi_i$ are operator concave, and since $P_q$ is monotone and jointly concave, $\Phi$ is operator concave. Its degree is $r-1$. At the identity $\Psi_i(1)=G_i^r$, and
\[
 \sum_iw_i\,1\#_qG_i^r=\sum_iw_iG_i^{rq}=\sum_iw_iG_i^t=1,
\]
so $\Phi(1)=1$. This is the point of the change of variables: the $G_i$ do not commute, yet the power mean of their $r$-th powers is known.

\emph{The trace condition.} Let $B_i(\varepsilon)=\Psi_i(1+\varepsilon K)$ and $X(\varepsilon)=\Phi(1+\varepsilon K)$, so that $X=\sum_iw_iX\#_qB_i$. The derivative of $f_B$ in $X$ at $X=1$ is a positive map with the value $(1-q)1$ at $1$, by monotonicity and homogeneity; hence it has norm $1-q<1$, and $X(\varepsilon)$ is differentiable by the implicit function theorem. Let primes denote derivatives at $\varepsilon=0$, where $X=1$ and $B_i=G_i^r$. As $1\#_qB=B^q$ and $X\#_qB=B^{1/2}(B^{-1/2}XB^{-1/2})^{1-q}B^{1/2}$, \eqref{eq:trace-derivative} yields
\[
 \Tr X'=\sum_iw_i\bigl[(1-q)\Tr(G_i^{rq}X')+q\Tr(G_i^{r(q-1)}B_i')\bigr].
\]
The first terms add up to $(1-q)\Tr X'$. Another application of \eqref{eq:trace-derivative}, now to $B_i'=D\Psi_i(1)[K]$, gives $\Tr(G_i^{r(q-1)}B_i')=(r-1)\Tr(G_i^{rq}K)$. Therefore
\[
 q\Tr X'=q(r-1)\sum_iw_i\Tr(G_i^tK)=q(r-1)\Tr K ,
\]
which is \eqref{eq:trace-condition} with $s=r-1$.

\emph{Conclusion.} Theorem~\ref{thm:tangent} gives $\lambda(\Phi(Y))^{1/(r-1)}\prec_w\lambda(Y)$. By \eqref{eq:Phi-power}, \ref{M3} with $q$ replaced by $1/r$, and H\"older's inequality with the exponents $\frac r{r-1}$ and $r$,
\[
\begin{aligned}
 \sum_{j\le k}\lambda_j\bigl(P_q(w;A^r)\bigr)^{1/r}
 &\le\sum_{j\le k}\lambda_j(\Phi(Y))^{1/r}\lambda_j(Y)^{1/r}\\
 &\le\Bigl(\sum_{j\le k}\lambda_j(\Phi(Y))^{\frac1{r-1}}\Bigr)^{\frac{r-1}r}\Bigl(\sum_{j\le k}\lambda_j(Y)\Bigr)^{\frac1r}
 \le\sum_{j\le k}\lambda_j(Y).
\end{aligned}\qedhere
\]
\end{proof}

\begin{proof}[Proof of \eqref{eq:step-all}]
Write $r=r_1\cdots r_m$ with $1\le r_j\le2$, put $\rho_j=r_1\cdots r_j$ and $a^{(j)}=\lambda(P_{t/\rho_j}(w;A^{\rho_j}))$. Relation \eqref{eq:step}, applied to the matrices $A_i^{\rho_{j-1}}$ and the order $t/\rho_{j-1}$, gives $(a^{(j)})^{1/r_j}\prec_wa^{(j-1)}$. Raising to the power $r_j\ge1$ preserves weak majorization by \ref{M2}, so
\[
 a^{(j)}\prec_w(a^{(j-1)})^{r_j}\qquad(1\le j\le m).
\]
If $a^{(j-1)}\prec_w(a^{(0)})^{\rho_{j-1}}$, then again by \ref{M2} $(a^{(j-1)})^{r_j}\prec_w(a^{(0)})^{\rho_j}$, and $a^{(j)}\prec_w(a^{(0)})^{\rho_j}$ by transitivity. Induction on $j$ proves \eqref{eq:step-all}.
\end{proof}

Applying \eqref{eq:step-all} at order $1$ to the inputs $A_i^t$ with $r=1/t$ gives another proof of \eqref{eq:BLY}. The step with roots uses operator concavity of $x^{r-1}$ for $r\le2$. The spectral projection argument in Section~\ref{sec:local} proves the stronger \eqref{eq:local-P} for all $t$, including $t<1/2$.

\subsection{Operator ideals}

Let $\mathcal H$ be a separable Hilbert space. For compact positive operators $A_1,\dots,A_n$ put $P_t(w;A)=\lim_{\varepsilon\downarrow0}P_t(w;A+\varepsilon1)$, the strong limit of a decreasing family.

\begin{theorem}\label{thm:compact}
Let $A_1,\dots,A_n$ be compact positive operators, $0<t\le1$, and let $\|\cdot\|_{\mathcal I}$ be the norm of a symmetrically normed ideal defined by a symmetric norming function. Then $\lambda(P_t(w;A))^t\prec_w\lambda(Q_t(w;A))^t$. If $Q_t(w;A)\in\mathcal I$, then $P_t(w;A)\in\mathcal I$ and $\|P_t(w;A)\|_{\mathcal I}\le\|Q_t(w;A)\|_{\mathcal I}$.
\end{theorem}
\phantomsection\label{proof:thm:compact}
\begin{proof}
Let $\pi$ be a projection of finite rank and $B_i$ positive invertible operators. With the unitary $U=2\pi-1$, joint concavity and covariance give
\[
 \tfrac12\bigl(P_t(w;B)+UP_t(w;B)U\bigr)\le P_t\bigl(w;\tfrac12(B+UBU)\bigr),
\]
and the arguments on the right are block diagonal for $\pi\oplus(1-\pi)$. Compression to the first summand gives $\pi P_t(w;B)\pi\le P_t(w;\pi B\pi)$, the right side being formed in the range of $\pi$. Take $B=A+\varepsilon1$, apply Theorem~\ref{thm:BLY} in the range of $\pi$ and let $\varepsilon\downarrow0$:
\[
 \sum_{j\le k}\lambda_j\bigl(\pi P_t(w;A)\pi\bigr)^t\le\sum_{j\le k}\lambda_j\bigl(Q_t(w;\pi A\pi)\bigr)^t\qquad(k\ge1).
\]
Let $\pi$ increase to $1$ along a sequence. Then $\pi A_i\pi\to A_i$ in norm, hence $Q_t(w;\pi A\pi)\to Q_t(w;A)$ in norm. The operator $P_t(w;A)$ is dominated by $\sum_iw_iA_i$, so it is compact, and $\pi P_t(w;A)\pi\to P_t(w;A)$ in norm. The inequalities pass to the limit. Apply \ref{M2} with power $1/t$, then Ky Fan's dominance theorem for symmetric norming functions.
\end{proof}

\section{The block matrix of the power mean}
\label{sec:canonical}

\begin{theorem}\label{thm:canonical}
Let $A_1,\dots,A_n$ be positive definite and let $X>0$ be the solution of
\begin{equation}
 X=\sum_iX\#A_i,\qquad\text{that is,}\qquad X=n^2P_{1/2}\bigl(\tfrac1n,\dots,\tfrac1n;A\bigr).
 \label{eq:X}
\end{equation}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The block matrix $Z_{ij}=(X\#A_i)X^{-1}(X\#A_j)$ is positive semidefinite, $Z_{ii}=A_i$ and $\sum_{i,j}Z_{ij}=X$.
\item $\lambda(X)^{1/2}\prec_w\lambda\bigl(\sum_iA_i^{1/2}\bigr)$. For every unitarily invariant norm $|\!|\!|\sqrt X|\!|\!|\le|\!|\!|\sum_i\sqrt{A_i}|\!|\!|$.
\item For every pair $i\ne j$, $\displaystyle X\ge\sum_kA_k+2\,(A_i\#A_j)$, with equality for $n=2$.
\end{enumerate}
\end{theorem}
\phantomsection\label{proof:thm:canonical}
\begin{proof}
(i) Put $Q_i=X\#A_i$. This is the positive definite solution of the Riccati equation $Q_iX^{-1}Q_i=A_i$. Hence $Z_{ii}=A_i$, $Z=VV^*$ with the block column $V_i=Q_iX^{-1/2}$, and $\sum_{i,j}Z_{ij}=XX^{-1}X=X$.

(ii) This is Theorem~\ref{thm:BLY} for $t=\frac12$ in its stronger form.

(iii) Let $G=A_i\#A_j$ and $X_0=A_i+A_j+2G$. Since $GA_i^{-1}G=A_j$, one has $(A_i+G)A_i^{-1}(A_i+G)=X_0$, that is $X_0\#A_i=A_i+G$, and likewise $X_0\#A_j=A_j+G$. For $n=2$ this shows $X=X_0$. In general let $W=X_0+\sum_{k\ne i,j}A_k$. By monotonicity
\[
 \sum_kW\#A_k\ \ge\ X_0\#A_i+X_0\#A_j+\sum_{k\ne i,j}A_k\#A_k=W ,
\]
and the comparison principle \eqref{eq:subsolution} gives $W\le X$.
\end{proof}

Part (ii) places the norm outside the sum. For the correction by a Karcher mean, the placement of the norm matters. Theorem~\ref{thm:root} below bounds $|\!|\!|(\sum_iA_i+\Gamma(p)\Lambda_p(A))^{1/2}|\!|\!|$ by $\sum_i|\!|\!|\sqrt{A_i}|\!|\!|$ with the sharp constant $\Gamma(p)$, and the bound $|\!|\!|\sum_i\sqrt{A_i}|\!|\!|$ is not available for general weights.

\begin{proposition}\label{prop:norm-position}
There are $2\times2$ matrices $A_1,A_2,A_3>0$ and weights $p$ such that
\[
 \Bigl\|\Bigl(\sum_iA_i+\Gamma(p)\Lambda_p(A)\Bigr)^{1/2}\Bigr\|_{\rm op}>\Bigl\|\sum_iA_i^{1/2}\Bigr\|_{\rm op}.
\]
\end{proposition}
\begin{proof}
Let $p=(\frac3{10},\frac12,\frac15)$, so that $\Gamma(p)=2(\frac35)^{-3/5}(\frac25)^{-2/5}=3.92026\ldots$ by \eqref{eq:Gamma-boundary}, and let $A_i=F_i^2$ with
\[
 F_1=\frac1{1000}\begin{pmatrix}16&58\\58&301\end{pmatrix},\qquad
 F_3=\frac1{1000}\begin{pmatrix}2&-2\\-2&18\end{pmatrix},\qquad F_2=1-F_1-F_3 .
\]
These matrices are positive definite and $\sum_iA_i^{1/2}=1$. The matrix
\[
 G_0=10^{-4}\begin{pmatrix}49&62\\62&495\end{pmatrix}
\]
is a lower bound for the Karcher mean. To verify this, set $H_i=G_0^{-1}A_i$ and $S=\sum_i p_i\log H_i$. Rational interval bounds give
\[
 0.02899<\Tr S<0.02900,\qquad 0.000153<\det S<0.000154 .
\]
Here are details to reproduce the bounds. For each $H=H_i$ with roots $\ell<h$ of its characteristic polynomial, use
$\log H=(\log\ell)1+(\log h-\log\ell)(H-\ell1)/(h-\ell)$.
Enclose each square root of a discriminant between consecutive multiples of $2^{-90}$. At each positive interval endpoint reduce the logarithm by powers of two to $1\le y\le2$. For $z=(y-1)/(y+1)$ use
\[
 0\le\log y-2\sum_{j=0}^{17}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{37}}{37(1-z^2)}
\]
also for $\log 2$. Substitution gives the displayed intervals. Since $G_0^{1/2}SG_0^{-1/2}$ is Hermitian, it is positive definite. The Karcher comparison~\cite{Yamazaki} gives $\Lambda_p(A)\ge G_0$. Indeed for $B_i=G_0^{-1/2}A_iG_0^{-1/2}$ we have $\sum_i p_i B_i^t\ge1+t\sum_i p_i\log B_i\ge1$, so $P_t(p;B)\ge1$ and we can let $t\downarrow0$.

Finally $\Gamma(p)>98/25$ by taking fifth powers. For $v=(5,-1)^{\mathsf T}$,
\[
 \frac{\langle v,(\sum_iA_i+\Gamma(p)\Lambda_p(A))v\rangle}{\langle v,v\rangle}
 \ge\frac{\langle v,(\sum_iA_i+(98/25)G_0)v\rangle}{26}
 =\frac{2601741}{2600000}>1 .\qedhere
\]
\end{proof}

\section{The Karcher mean: sharp completions}
\label{sec:karcher}

Let $n\ge2$, let $A_1,\ldots,A_n$ be positive definite, and let $\Lambda_p(A)$ be the Karcher mean for a probability vector $p$, defined by \eqref{eq:karcher} with $w=p$. Arguments of weight zero are omitted from the equation. We write $\Lambda(A)$ for equal weights and $S=\sum_iA_i$. For positive semidefinite inputs the mean is the decreasing limit of $\Lambda_p(A+\varepsilon1)$ as $\varepsilon\downarrow0$.

For equal weights the main inequality of the second part is
\begin{equation}
 \boxed{\quad
 \Tr\sqrt{S+n(n-1)\Lambda(A)}\le\sum_i\Tr\sqrt{A_i} .
 \quad}
 \label{eq:intro-root}
\end{equation}
The same assertion holds after any rectangular congruence $A_i\mapsto TA_iT^*$, and its Ky Fan versions give the corresponding statement \eqref{eq:intro-norms} for every unitarily invariant norm. The coefficient is forced by the scalar tuple $A_i=1$.

All these inequalities are realized by one block matrix. There exists a positive block matrix $P_+=(P_{ij})$ such that
\begin{equation}
 (P_+)_{ii}=A_i,
 \qquad JP_+J^*\ge S+n(n-1)\Lambda(A),
 \qquad J=[1\ \cdots\ 1].
 \label{eq:intro-positive}
\end{equation}
If $(P_+)_{ij}=R_iR_j^*$, then the singular values of $\sqrt{S+n(n-1)\Lambda(A)}$ are bounded one by one by those of $\sum_iR_i$. The triangle inequality for the rectangular factors $R_i$ proves \eqref{eq:intro-root} and the stated norm extensions.

The affine transformation
\begin{equation}
 K=\frac{nD-P_+}{n-1},\qquad D=\diag(A_1,\ldots,A_n),
 \label{eq:intro-affine}
\end{equation}
turns this positive realization into a covariance completion:
\begin{equation}
 \boxed{\quad
 K\ge0,\qquad K_{ii}=A_i,\qquad
 K\le\frac n{n-1}D,\qquad
 JKJ^*\le S-n\Lambda(A).
 \quad}
 \label{eq:intro-negative}
\end{equation}
Positivity in \eqref{eq:intro-affine} follows from the universal block inequality $P_+\le nD$. The factor $n/(n-1)$ is optimal, and the same $K$ controls every linear combination of its block rows.

The construction can be carried out on a prescribed graph. Figure~\ref{fig:spectrum} displays three choices for six inputs of equal weight. Every choice gives the same correction $6\Lambda(A)$, and its full block bound is determined by the least adjacency eigenvalue.

\begin{figure}[!htbp]
 \centering
 \input{fig_spectrum.tex}
 \caption{Three graph supports for six inputs of equal weight. A positive block matrix $Z$ is multiplied entrywise by the scalar graph Laplacian. For an $r$-regular graph the resulting bound is $K\le[1-\lambda_{\min}(A_G)/r]D$, while $JKJ^*\le S-6\Lambda(A)$ remains unchanged. The six-cycle needs $2D$. Two triangles use the same number of edges and need $3D/2$, and the complete graph needs $6D/5$. The vertical lines mark the largest eigenvalue of the normalized Laplacian.}
 \label{fig:spectrum}
\end{figure}

For general $p$, let $\mathcal R(p)$ be the set of probability distributions $r=(r_{ij})_{i<j}$ on unordered pairs satisfying
\[
 \sum_{j\ne i}r_{ij}=2p_i,
\]
where $r_{ij}=r_{ji}$. The sharp coefficient replacing $n(n-1)$ in \eqref{eq:intro-root} is
\begin{equation}
 \Gamma(p)=
 \begin{cases}
 2\exp\bigl(\max_{r\in\mathcal R(p)}H(r)\bigr),&\max_i p_i\le1/2,\\
 0,&\max_i p_i>1/2,
 \end{cases}
 \qquad H(r)=-\sum_{i<j}r_{ij}\log r_{ij}.
 \label{eq:Gamma-intro}
\end{equation}
This coefficient is a finite entropy optimization and also the capacity of a quadratic polynomial. In the capacity theorem below the target weights $p$ and the graph weights are chosen independently.

The trace comparison between the Karcher and log-Euclidean means follows from the log-majorization theorem recorded in \cite[Theorem~1]{BJL}, which attributes that part to Hiai and Petz. The scalar trace optimization over positive blocks with prescribed diagonal, for the complete graph, is the multivariate SDP fidelity of \cite[Definition~5.8 and Remark~5.9]{Multifidelity}; its fidelity comparisons, together with Golden--Thompson, give related trace bounds. The argument below uses congruence and separation to produce one operator-valued witness, and it proves the finite trace comparison locally before extending the construction to every von Neumann algebra. Polynomial capacity and its Newton-polytope criterion are established notions; see \cite[Definition~1.1 and Facts~2.12--2.13]{GurvitsLeake}. Here that capacity is the sharp Karcher coefficient for arbitrary prescribed edge weights, and the same completion retains the graph spectral bound.

\section{The weighted capacity of an edge polynomial}
\label{sec:capacity}

Let $E$ be a nonempty set of unordered pairs from $\{1,\ldots,n\}$, and choose $a_{ij}>0$ for $\{i,j\}\in E$. Define
\[
 f_a(x)=2\sum_{\{i,j\}\in E}a_{ij}x_ix_j,
 \qquad x_i>0.
\]
For a probability vector $p$, its weighted capacity is
\begin{equation}
 \kappa(a,p)=\capacity_{2p}(f_a)
 :=\inf_{x_i>0}\frac{f_a(x)}{\prod_i x_i^{2p_i}}.
 \label{eq:capacity}
\end{equation}
Let $\mathcal R_E(p)$ consist of edge probability distributions with vertex marginals $2p$. Empty feasible sets are allowed. We use $0\log0=0$.

\begin{lemma}[Capacity and entropy]\label{lem:capacity}
If $\mathcal R_E(p)=\varnothing$, then $\kappa(a,p)=0$. Otherwise
\begin{equation}
 \boxed{\quad
 \kappa(a,p)=2\exp\max_{r\in\mathcal R_E(p)}
 \left\{H(r)+\sum_{\{i,j\}\in E}r_{ij}\log a_{ij}\right\}.
 \quad}
 \label{eq:capacity-entropy}
\end{equation}
In particular, the capacity is positive if and only if $p$ lies in the convex hull of the edge midpoint vectors $(e_i+e_j)/2$.
\end{lemma}

\begin{proof}
Put $b_{ij}=e_i+e_j$ and $m=2p$. With $x_i=e^{y_i}$, the logarithm of half the capacity is
\begin{equation}
 \inf_{y\in\R^n}\log\sum_{e\in E}a_e e^{\ip{b_e-m}{y}}.
 \label{eq:log-capacity}
\end{equation}
If $m\notin\operatorname{conv}\{b_e\}$, strict separation provides $u$ with $\ip{b_e-m}{u}<0$ for every $e$. Letting $y=tu$ and $t\to\infty$ makes \eqref{eq:log-capacity} tend to $-\infty$.

Suppose that $m$ belongs to this convex hull. Let $F$ be its minimal face containing $m$, so $m$ lies in the relative interior of $F$. Every face of a polytope is exposed. Choose $u$ with
\[
 \ip{b_e-m}{u}=0\quad(b_e\in F),
 \qquad \ip{b_e-m}{u}<0\quad(b_e\notin F).
\]
The full sum in \eqref{eq:log-capacity} dominates its restriction to $F$. Conversely, at $y=z+tu$, its terms outside $F$ tend to zero as $t\to\infty$. Therefore its infimum equals the infimum of the restricted sum. Every feasible $r$ is supported on $F$, since averaging the displayed inequalities with weights $r_e$ gives zero.

Write $L=\operatorname{span}\{b_e-m:b_e\in F\}$. Since zero lies in the relative interior of the convex hull of these shifted exponents, there is $c>0$ such that
\[
 \max_{b_e\in F}\ip{b_e-m}{y}\ge c\norm{y}\qquad(y\in L).
\]
For $L\ne\{0\}$ this follows first on the compact unit sphere and then by homogeneity. Consequently the logarithm of the restricted sum is coercive on $L$ and attains its minimum at $y_*$. If $L=\{0\}$ the sum is constant and the same conclusion holds.

At the minimum, define
\[
 r_e=\frac{a_e e^{\ip{b_e-m}{y_*}}}
 {\sum_{b_f\in F}a_f e^{\ip{b_f-m}{y_*}}}
 \quad(b_e\in F),\qquad r_e=0\quad(b_e\notin F).
\]
The gradient condition gives $\sum_e r_e(b_e-m)=0$, so $r\in\mathcal R_E(p)$. Taking logarithms and averaging yields
\[
 H(r)+\sum_e r_e\log a_e
 =\log\sum_{b_e\in F}a_e e^{\ip{b_e-m}{y_*}}.
\]
For an arbitrary feasible $r$, weighted AM--GM gives
\[
 \sum_ea_ex_ix_j
 \ge\prod_{r_e>0}\left(\frac{a_ex_ix_j}{r_e}\right)^{r_e}
 =\exp\left(H(r)+\sum_e r_e\log a_e\right)\prod_i x_i^{2p_i}.
\]
The preceding minimizing distribution attains the matching dual value, including boundary faces. This proves \eqref{eq:capacity-entropy}.
\end{proof}

For the complete graph with $a_{ij}=1$, the convex hull of the vectors $e_i+e_j$ is
\[
 \{s\in[0,1]^n:\ \sum_i s_i=2\}.
\]
Indeed, a vertex cannot have two fractional coordinates, and precisely one fractional coordinate is incompatible with the integral coordinate sum. Hence $\mathcal R(p)$ is nonempty if and only if $\max p_i\le1/2$, and \eqref{eq:capacity-entropy} gives \eqref{eq:Gamma-intro}. Uniform $r$ gives $\Gamma(1/n,\ldots,1/n)=n(n-1)$. If $p_1=1/2$, every feasible edge is incident to vertex 1 and
\begin{equation}
 \Gamma(p)=2\prod_{j\ge2}(2p_j)^{-2p_j}.
 \label{eq:Gamma-boundary}
\end{equation}
For three positive balanced weights, $r_{ij}=1-2p_k$ for $\{i,j,k\}=\{1,2,3\}$, which gives an explicit formula for $\Gamma(p)$.

\section{The finite trace comparison}
\label{sec:trace}

We use the standard properties of the Karcher mean: congruence covariance, joint concavity, scalar homogeneity, direct-sum compatibility, and monotone continuity. These properties and the operator Karcher equation are proved in \cite[Theorems~6.3, 6.6 and Section~7]{LawsonLim}. Existence in every unital C*-algebra is proved in \cite{LawsonCstar}. The finite trace argument below establishes the needed comparison without a dimension assumption.

\begin{lemma}\label{lem:trace}
Let $\M$ have a faithful normal finite trace $\tau$. For positive invertible $C_i\in\M$,
\begin{equation}
 \tau\Lambda_p(C)\le\tau\exp\left(\sum_i p_i\log C_i\right).
 \label{eq:trace-cart}
\end{equation}
If $r\in\mathcal R_E(p)$ and $h_{ij}=\tau(C_i^{1/2}C_j^{1/2})$, then
\begin{equation}
 \tau\Lambda_p(C)\le\prod_{e\in E}h_e^{r_e},
 \qquad
 2\sum_{e\in E}a_e h_e\ge\kappa(a,p)\tau\Lambda_p(C).
 \label{eq:trace-edge}
\end{equation}
\end{lemma}

\begin{proof}
For $X,Y>0$, put $D_\tau(X\Vert Y)=\tau[X(\log X-\log Y)]$. We first justify
\begin{equation}
 D_\tau(X\Vert Y)
 \le-\tau[X\log(X^{-1/2}YX^{-1/2})].
 \label{eq:BS}
\end{equation}
The argument uses only operator Jensen for $-\log$; see \cite{HansenPedersen}.

On $L^2(\M,\tau)$, let $L_Y$ and $R_X$ denote left and right multiplication. The perspective
\[
 \mathcal P_f(U,V)=V^{1/2}f(V^{-1/2}UV^{-1/2})V^{1/2},
 \qquad f(t)=-\log t,
\]
is jointly convex and homogeneous. To see the associated subadditivity directly, put $U=\sum U_j$, $V=\sum V_j$, and $C_j=V_j^{1/2}V^{-1/2}$. Then $\sum C_j^*C_j=I$, and operator Jensen applied to $V_j^{-1/2}U_jV_j^{-1/2}$ gives
\[
 \mathcal P_f\left(\sum_jU_j,\sum_jV_j\right)
 \le\sum_j\mathcal P_f(U_j,V_j).
\]
The operators $L_Y$ and $R_X$ commute, and
\[
 \ip{1}{\mathcal P_{-\log}(L_Y,R_X)1}=D_\tau(X\Vert Y).
\]
Therefore $D_\tau$ is subadditive in pairs.

Set $T=X^{-1/2}YX^{-1/2}$. Approximate it in norm by positive invertible finite spectral sums $T_m=\sum_jt_jE_j$, and put $X_j=X^{1/2}E_jX^{1/2}$. Subadditivity gives
\[
 D_\tau(X\Vert X^{1/2}T_mX^{1/2})
 \le\sum_jD_\tau(X_j\Vert t_jX_j)
 =-\sum_j\log(t_j)\tau(X_j).
\]
For singular $X_j$, apply the inequality first to the invertible pairs $(X_j+\delta1,t_j(X_j+\delta1))$ and let $\delta\downarrow0$. The sums converge in norm to invertible limits. Passing to $m\to\infty$ proves \eqref{eq:BS}.

Now let $G=\Lambda_p(C)$ and $H=\sum_i p_i\log C_i$. Sum \eqref{eq:BS} for $(X,Y)=(G,C_i)$ with weights $p_i$. The Karcher equation gives
\begin{equation}
 \tau(GH)\ge\tau(G\log G).
 \label{eq:entropy-step}
\end{equation}
For $\rho>0$ with $\tau\rho=1$, the Gibbs inequality is
\begin{equation}
 \log\tau e^H\ge\tau(\rho H)-\tau(\rho\log\rho).
 \label{eq:gibbs}
\end{equation}
It follows from $D_\tau(\rho\Vert e^H/\tau e^H)\ge0$. For completeness, this nonnegativity follows by scalar Jensen for $-\log$, applied to the spectral measure of $L_\sigma R_\rho^{-1}$ at the unit vector $\rho^{1/2}$, where $\sigma=e^H/\tau e^H$. The expectation of that positive operator is $\tau\sigma=1$.

Taking $\rho=G/\tau G$ in \eqref{eq:gibbs} and using \eqref{eq:entropy-step} yields $\log\tau e^H\ge\log\tau G$, proving \eqref{eq:trace-cart}. Equality in \eqref{eq:gibbs} at $\rho=e^H/\tau e^H$ also shows that $H\mapsto\log\tau e^H$ is convex.

The degree constraints on $r$ give
\[
 H=\sum_{\{i,j\}\in E}r_{ij}\frac{\log C_i+\log C_j}{2}.
\]
Log-convexity and Golden--Thompson therefore imply
\[
 \tau\Lambda_p(C)
 \le\prod_e\left[\tau e^{(\log C_i+\log C_j)/2}\right]^{r_e}
 \le\prod_e h_e^{r_e}.
\]
Golden--Thompson in a finite trace algebra follows, for example, by setting the first argument to zero in the stronger triple inequality of \cite{Randrianantoanina}. Finally,
\[
 2\sum_ea_eh_e
 \ge2\exp\left(H(r)+\sum_er_e\log a_e\right)\prod_eh_e^{r_e}.
\]
Maximize over $r$ and apply Lemma~\ref{lem:capacity}. If the feasible set is empty, the claimed lower bound has coefficient zero and is immediate.
\end{proof}

\section{Positive completions inside every von Neumann algebra}
\label{sec:completion}

For $Z=(Z_{ij})\in M_n(\M)$, define
\[
 \Psi_a(Z)=\sum_{\{i,j\}\in E}a_{ij}(Z_{ij}+Z_{ji}).
\]

\begin{theorem}[Weighted positive block completion]\label{thm:master}
Let $\M$ be any von Neumann algebra, let $A_i\in\M_+$, and let $p$ be a probability vector. For arbitrary prescribed positive edge weights $a_e$, there exists
\begin{equation}
 Z\in M_n(\M)_+,
 \qquad Z_{ii}=A_i,
 \qquad \boxed{\ \Psi_a(Z)\ge\kappa(a,p)\Lambda_p(A).\ }
 \label{eq:master}
\end{equation}
The coefficient $\kappa(a,p)$ is the largest universal coefficient, already for positive scalar inputs. The statement has no injectivity, separability, or trace hypothesis on $\M$.
\end{theorem}

\phantomsection\label{proof:thm:master}
\begin{proof}
We first assume invertible inputs and a faithful normal finite trace $\tau$. The set
\[
 \mathcal C_A=\{Z\in M_n(\M)_+:Z_{ii}=A_i\}
\]
is convex and ultraweakly compact. Each off-diagonal block satisfies $\norm{Z_{ij}}\le\norm{A_i}^{1/2}\norm{A_j}^{1/2}$, by positivity of its two-by-two principal block, so the set is bounded; its constraints are ultraweakly closed.

Fix $W>0$ invertible in $\M$. Put
\begin{equation}
 C_i=W^{1/2}A_iW^{1/2},\qquad
 V_i=W^{-1/2}C_i^{1/2},\qquad
 Z^{(W)}_{ij}=V_iV_j^*.
 \label{eq:Gram-W}
\end{equation}
The matrix $Z^{(W)}$ is positive and has diagonal $A_i$. Cyclicity of the trace, Lemma~\ref{lem:trace}, and congruence covariance give
\begin{align}
 \tau[W\Psi_a(Z^{(W)})]
 &=2\sum_ea_e\tau(C_i^{1/2}C_j^{1/2})\notag\\
 &\ge\kappa(a,p)\tau\Lambda_p(C)
 =\kappa(a,p)\tau[W\Lambda_p(A)].
 \label{eq:weighted-direction}
\end{align}
Every normal positive functional is $X\mapsto\tau(hX)$ for some $h\in L^1(\M,\tau)_+$. The invertible bounded densities $h_m=\min(h,m)+m^{-1}1$ converge in $L^1$ to $h$. Since $\Psi_a(\mathcal C_A)$ is uniformly norm bounded, \eqref{eq:weighted-direction} implies
\[
 \sup_{Z\in\mathcal C_A}\varphi(\Psi_a(Z))
 \ge\kappa(a,p)\varphi(\Lambda_p(A))
\]
for every normal positive functional $\varphi$.

The set $\Psi_a(\mathcal C_A)-\M_+$ is ultraweakly closed and convex: it is the sum of a compact set and a closed cone. If it did not contain $\kappa(a,p)\Lambda_p(A)$, separation would provide a normal positive functional violating the last inequality. This proves \eqref{eq:master} in the finite trace case.

\medskip\noindent\emph{Semifinite algebras.}
Suppose $\M$ has a faithful normal semifinite trace $\tau$. The projections $e$ with $\tau(e)<\infty$, directed by inclusion, increase strongly to 1. They are directed because $\tau(e\vee f)\le\tau(e)+\tau(f)$; their supremum is 1 by semifiniteness. Apply the finite trace result in $e\M e$ to $eA_ie$. We obtain $Z^{(e)}\in M_n(e\M e)_+$ with diagonal $eA_ie$ and
\[
 \Psi_a(Z^{(e)})\ge\kappa(a,p)\Lambda_p^{e\M e}(eA_ie).
\]
The compression inequality has the required direction
\begin{equation}
 e\Lambda_p^\M(A)e\le\Lambda_p^{e\M e}(eA_ie).
 \label{eq:compression}
\end{equation}
Indeed, let $U=2e-1$. Joint concavity and unitary covariance give
\[
 \Lambda_p\left(\frac{A_i+UA_iU}{2}\right)
 \ge\frac{\Lambda_p(A)+U\Lambda_p(A)U}{2}.
\]
The inputs on the left are block diagonal for $e\oplus(1-e)$. Their mean is the direct sum of the corner means, by the Karcher equation and uniqueness. Its $e$-corner proves \eqref{eq:compression}.

Extend $Z^{(e)}$ by zero outside $e$. Every positive block matrix satisfies
\begin{equation}
 Z\le n\diag(Z_{11},\ldots,Z_{nn}),
 \label{eq:universal-block}
\end{equation}
as follows by factoring $Z=RR^*$ and applying Cauchy--Schwarz to $\sum_iR_i^*x_i$. Thus $Z^{(e)}$ is uniformly bounded. An ultraweakly convergent subnet has a positive limit $Z$ with diagonal $A_i$. Combining \eqref{eq:compression} with the corner bound and passing to the limit proves \eqref{eq:master} in $\M$.

\medskip\noindent\emph{General von Neumann algebras.}
Choose a faithful normal semifinite weight $\varphi$ on $\M$. Its continuous core
\[
 \N=\M\rtimes_{\sigma^\varphi}\R
\]
is semifinite, and the fixed-point algebra of the dual action $\theta:\R\to\operatorname{Aut}(\N)$ is the embedded $\M$. These general-weight statements, including the absence of a separability assumption, are proved in \cite[Theorem~10.15]{HiaiLectures}. Apply the semifinite result in $\N$. The Karcher mean agrees with the mean in $\M$ by uniqueness of \eqref{eq:karcher}.

For the resulting $Z\in M_n(\N)_+$, form the ultraweak averages
\[
 Z_T=\frac1{2T}\int_{-T}^T\theta_s^{(n)}(Z)\,ds.
\]
They remain positive, retain the diagonal $A_i$, and satisfy \eqref{eq:master}, because $\theta_s$ fixes the inputs and their mean. For each fixed $t$,
\[
 \norm{\theta_t^{(n)}(Z_T)-Z_T}
 \le\frac{|t|}{T}\norm{Z}\qquad(T\ge|t|).
\]
An ultraweak cluster point as $T\to\infty$ is therefore fixed by every $\theta_t$. Its entries lie in $\M$, and all constraints pass to the limit.

\medskip\noindent\emph{Semidefinite inputs and sharpness.}
For $A_i\ge0$, apply the invertible result to $A_i+\varepsilon1$. The witnesses are uniformly bounded for $0<\varepsilon\le1$. An ultraweak cluster point has the required diagonal, while the Karcher means decrease strongly to their semidefinite extension. This proves the theorem for all stated inputs.

For positive scalars $A_i=x_i^2$, every positive completion satisfies $\Ree Z_{ij}\le x_ix_j$. Hence
\[
 \Psi_a(Z)\le2\sum_e a_ex_ix_j.
\]
A universal coefficient $c$ must therefore satisfy
$c\le f_a(x)/\prod_i x_i^{2p_i}$ for every $x>0$. Taking the infimum proves $c\le\kappa(a,p)$.
\end{proof}

\section{Square-root inequalities and contraction factorizations}
\label{sec:root}

\begin{proposition}[Positive completion and nuclear-norm tests]\label{prop:equivalence}
For PSD matrices $A_1,\ldots,A_n,B$ of size $d$, the following are equivalent:
\begin{enumerate}
\item There is $P\ge0$ with $P_{ii}=A_i$ and $JPJ^*\ge B$.
\item There are square contractions $U_i$ such that $\sum_iA_i^{1/2}U_i=B^{1/2}$.
\item For every rectangular $T$,
\begin{equation}
 \Tr\sqrt{TBT^*}\le\sum_i\Tr\sqrt{TA_iT^*}.
 \label{eq:nuclear-test}
\end{equation}
\end{enumerate}
It suffices in condition 3 to test square PSD $T$. Every one of the conditions implies the corresponding inequality for all unitarily invariant norms, including every Ky Fan norm. Conditions 1 and 2 are also equivalent internally in any von Neumann algebra.
\end{proposition}

\begin{proof}
Factor $P=RR^*$ with block rows $R_i$, and put $F=\sum_iR_i$. Since $FF^*\ge B$, Douglas factorization gives a contraction $L$ with $FL=B^{1/2}$. The inequality $(R_iL)(R_iL)^*\le A_i$ gives $R_iL=A_i^{1/2}U_i$ for a contraction $U_i$. Summing proves condition 2. Douglas factorization is valid inside rectangular matrices over a von Neumann algebra: the usual regularized inverse construction is bounded and its weak limit remains in that algebra. This also follows from the proof of \cite{Douglas}.

Conversely, put $V_i=A_i^{1/2}U_i$ and $D_i=(A_i-V_iV_i^*)^{1/2}$. Take $R_i$ to have $V_i$ in a common summand, $D_i$ in its own additional summand, and zero in the others. Then $R_iR_i^*=A_i$ and
\[
 \left(\sum_iR_i\right)\left(\sum_iR_i\right)^*
 =B+\sum_iD_i^2\ge B.
\]
This proves condition 1, including its algebra-internal form.

Condition 2 implies condition 3 by the nuclear-norm triangle inequality and the ideal property:
\[
 \norm{TB^{1/2}}_*
 =\norm{\sum_iTA_i^{1/2}U_i}_*
 \le\sum_i\norm{TA_i^{1/2}}_*.
\]
These are the traces in \eqref{eq:nuclear-test}. The same argument applies to every unitarily invariant norm.

For the converse, the compact convex set
\[
 \mathcal C=\sum_i A_i^{1/2}\{U:\norm{U}_{\mathrm{op}}\le1\}
\]
has support function $\sum_i\norm{Y^*A_i^{1/2}}_*$ at $Y$ under the real pairing $\Ree\Tr(Y^*X)$. Condition 3 gives
\[
 \Ree\Tr(Y^*B^{1/2})\le\norm{Y^*B^{1/2}}_*
 \le\sum_i\norm{Y^*A_i^{1/2}}_*.
\]
Separation yields $B^{1/2}\in\mathcal C$, proving condition 2. Finally the singular values of $TX^{1/2}$ depend on $T$ only through $T^*T$, so $T$ can be replaced by the square PSD matrix $(T^*T)^{1/2}$ in every nuclear test.
\end{proof}

\begin{theorem}[Sharp square-root inequality]\label{thm:root}
Let $A_i\ge0$ be matrices of the same size, let $p$ be any probability vector, and let $\Gamma(p)$ be given by \eqref{eq:Gamma-intro}. Put
\[
 B=\sum_iA_i+\Gamma(p)\Lambda_p(A).
\]
For every rectangular $T$ and every unitarily invariant norm,
\begin{equation}
 \boxed{\quad
 \norm{\sqrt{TBT^*}}_\nu
 \le\sum_i\norm{\sqrt{TA_iT^*}}_\nu.
 \quad}
 \label{eq:root-all}
\end{equation}
In particular, for every $k$, with eigenvalues ordered decreasingly and zeros added when needed,
\begin{equation}
 \sum_{j=1}^k\lambda_j(TBT^*)^{1/2}
 \le\sum_i\sum_{j=1}^k\lambda_j(TA_iT^*)^{1/2}.
 \label{eq:ky-fan}
\end{equation}
The coefficient $\Gamma(p)$ is the largest coefficient valid uniformly even in the trace case $T=I$. There is one positive completion with diagonal $A_i$ and block sum at least $B$, and one collection of contractions satisfying
\begin{equation}
 \sum_iA_i^{1/2}U_i=B^{1/2}.
 \label{eq:root-factorization}
\end{equation}
These last two statements hold internally in every von Neumann algebra.
\end{theorem}

\phantomsection\label{proof:thm:root}
\begin{proof}
Apply Theorem~\ref{thm:master} to the complete graph with $a_{ij}=1$. Its capacity is $\Gamma(p)$ by Lemma~\ref{lem:capacity}. Thus $Z\ge0$, $Z_{ii}=A_i$, and
\[
 JZJ^*=\sum_iA_i+\sum_{i<j}(Z_{ij}+Z_{ji})\ge B.
\]
Proposition~\ref{prop:equivalence} proves all assertions except scalar sharpness of the norm inequality. For $A_i=x_i^2$, its trace version is
\[
 \sqrt{\sum_ix_i^2+c\prod_ix_i^{2p_i}}\le\sum_ix_i.
\]
Squaring gives $c\le2\sum_{i<j}x_ix_j/\prod_ix_i^{2p_i}$. Taking the infimum gives $c\le\Gamma(p)$.
\end{proof}

\begin{corollary}[Operator ideals and semifinite trace norms]\label{cor:ideals}
Let $A_i$ be bounded positive operators on an arbitrary Hilbert space, and put $B=\sum_iA_i+\Gamma(p)\Lambda_p(A)$. For every bounded rectangular operator $T$ and every symmetrically normed operator ideal with its standard rectangular extension,
\[
 \norm{\sqrt{TBT^*}}_{\mathcal I}
 \le\sum_i\norm{\sqrt{TA_iT^*}}_{\mathcal I}
\]
whenever the right side is finite. In particular this holds for all Schatten norms of order $r\ge1$ and for the operator norm. If the inputs and $T$ belong to a semifinite von Neumann algebra with trace $\tau$, the same inequality holds for each noncommutative $L^r(\M,\tau)$ norm, $1\le r\le\infty$, whenever the right side is finite.
\end{corollary}

\begin{proof}
Use the algebra-internal identity \eqref{eq:root-factorization}. Multiplication by $T$, the triangle inequality, and the ideal inequality $\norm{XU_i}\le\norm{X}$ prove the assertion. The singular values of $TX^{1/2}$ are those of $(TXT^*)^{1/2}$, with zero singular values added as needed. The same polar-decomposition identity and right-multiplication bound hold for noncommutative $L^r$ norms.
\end{proof}

Scalar homogeneity gives the useful rescaled form, for $s_i>0$,
\[
 \Tr\sqrt{\sum_i s_i^2A_i+
 \Gamma(p)\Bigl(\prod_i s_i^{2p_i}\Bigr)\Lambda_p(A)}
 \le\sum_i s_i\Tr\sqrt{A_i}.
\]
For equal weights the coefficient is $n(n-1)$, with equality for coincident scalar inputs. All matrix assertions hold over the reals as well: complexify real inputs, and average a feasible positive completion with its complex conjugate before taking a real factorization.

\section{Graph Laplacians and covariance bounds}
\label{sec:laplacian}

Extend $a_{ij}$ symmetrically, set $a_{ii}=0$, and put
\[
 d_i=\sum_ja_{ij},\qquad
 D_a=\diag(d_i),\qquad
 L_a=D_a-a.
\]
We first assume $d_i>0$. The normalized Laplacian has largest eigenvalue
\begin{equation}
 \beta(a)=\lambda_{\max}(D_a^{-1/2}L_aD_a^{-1/2})
 =1-\lambda_{\min}(D_a^{-1/2}aD_a^{-1/2}).
 \label{eq:beta}
\end{equation}

\begin{theorem}[Capacity and graph spectral bound]\label{thm:laplacian}
For $A_i\in\M_+$ in any von Neumann algebra, there exists $K\in M_n(\M)_+$ with
\begin{equation}
 \begin{gathered}
 K_{ii}=A_i,\qquad K_{ij}=0\quad(i\ne j,\ a_{ij}=0),\\
 K\le\beta(a)\diag(A_i),\qquad
 JKJ^*\le\sum_iA_i-c(a,p)\Lambda_p(A),
 \end{gathered}
 \label{eq:laplacian-main}
\end{equation}
where
\begin{equation}
 c(a,p)=\kappa(a,p)\prod_i d_i^{-p_i}.
 \label{eq:c-ap}
\end{equation}
The target probability vector $p$ is independent of the normalized degree distribution of $a$.

More precisely, apply Theorem~\ref{thm:master} to $A_i/d_i$, obtaining $Z$. The same witness $K=L_a\circ Z$ satisfies, for every scalar diagonal majorant,
\begin{equation}
 \diag(b_i)\ge L_a
 \quad\Longrightarrow\quad
 K\le\diag((b_i/d_i)A_i).
 \label{eq:all-majorants}
\end{equation}
\end{theorem}

\begin{proof}
The identities
\[
 D_a\pm a=\sum_{i<j}a_{ij}(e_i\pm e_j)(e_i\pm e_j)^T
\]
give $L_a\ge0$ and $L_a\le\beta(a)D_a$. The block Schur product theorem applied to the positive matrix $Z$ yields
\[
 L_a\circ Z\ge0,
 \qquad (\beta(a)D_a-L_a)\circ Z\ge0.
\]
These are positivity and the claimed block bound. Its diagonal is $d_i(A_i/d_i)=A_i$, and its block sum is $S-\Psi_a(Z)$. By Theorem~\ref{thm:master} and scalar homogeneity,
\[
 \Psi_a(Z)\ge\kappa(a,p)\Lambda_p(A_i/d_i)
 =c(a,p)\Lambda_p(A).
\]
Replacing $\beta(a)D_a$ by any diagonal majorant proves \eqref{eq:all-majorants}.
\end{proof}

An isolated vertex of positive $p$ makes the capacity zero. Isolated vertices of zero $p$ can be removed before the construction and their unweighted diagonal blocks added independently.

The coefficient in \eqref{eq:c-ap} has a useful expression in relative entropy. Put
\[
 m_a=\sum_{e\in E}a_e,\qquad q_e=a_e/m_a,
 \qquad s_i=d_i/(2m_a),
\]
and, when $\mathcal R_E(p)$ is nonempty, define
\[
 I_a(p)=\min_{r\in\mathcal R_E(p)}D(r\Vert q),
 \qquad D(r\Vert q)=\sum_e r_e\log(r_e/q_e).
\]
Lemma~\ref{lem:capacity} gives
\begin{equation}
 \boxed{\quad
 c(a,p)=e^{H(p)}\exp\bigl[-I_a(p)+D(p\Vert s)\bigr]
 \le e^{H(p)}.
 \quad}
 \label{eq:mismatch}
\end{equation}
To verify the last inequality, put mass $r_e/2$ and $q_e/2$ on each incidence $(i,e)$ with $i\in e$. Their relative entropy is $D(r\Vert q)$ and their vertex marginals are $p,s$. The log-sum inequality gives $D(r\Vert q)\ge D(p\Vert s)$. If $p=s$, choose $r=q$; then the loss in \eqref{eq:mismatch} is zero. This separates the target weights from the graph chosen for its spectral bound.

\begin{theorem}[Sharp graph-supported coefficient]\label{thm:graph}
Let $G$ be a simple graph and let $p$ be a probability vector. A positive universal coefficient in
\begin{equation}
 K\ge0,\quad K_{ii}=A_i,\quad K_{ij}=0\ (ij\notin E(G),\ i\ne j),
 \quad JKJ^*\le\sum_iA_i-c\Lambda_p(A)
 \label{eq:graph-target}
\end{equation}
exists if and only if $p$ is in the convex hull of the edge midpoint vectors. In that case the largest coefficient is $c=e^{H(p)}$.

For every specified symmetric $Q=(q_{ij})$ with $q_{ij}\ge0$, $q_{ii}=0$, graph support, and $\sum_jq_{ij}=p_i$, a witness at this full coefficient also satisfies
\begin{equation}
 K\le\left[1-\lambda_{\min}(P^{-1/2}QP^{-1/2})\right]\diag(A_i),
 \qquad P=\diag(p_i),
 \label{eq:degree-budget}
\end{equation}
on the positive-weight indices. One can choose such a degree realization with at most $n$ positive edge weights.
\end{theorem}

\phantomsection\label{proof:thm:graph}
\begin{proof}
For an empty graph the coefficient is zero, so assume the graph has an edge. Feasibility of the edge midpoint representation is equivalent to existence of $Q$ with the stated degrees. For $a=Q$, the distribution $r=2q$ is feasible. The entropy expression in Lemma~\ref{lem:capacity} is
\[
 H(r)+\sum_e r_e\log q_e=-\log2-D(r\Vert2q),
\]
whose maximum is $-\log2$. Hence $\kappa(Q,p)=1$, and Theorem~\ref{thm:laplacian} gives the coefficient $\prod_i p_i^{-p_i}=e^{H(p)}$ with \eqref{eq:degree-budget}. Zero-weight indices are added independently.

For sharpness, take scalar $A_i=p_i$. Then $S=1$ and $\Lambda_p(A)=e^{-H(p)}$, so positivity of the block sum gives $c\le e^{H(p)}$. If strictly positive scalars are required, approximate zero-weight coordinates by positive numbers.

If the edge midpoint condition fails, separation gives $x\in\R^n$ with $x_i+x_j\ge0$ on every edge and $\sum_i p_ix_i<0$. For $t>1$, let $A_i=t^{-2x_i}$. Every graph-supported scalar positive completion satisfies
\[
 S-JKJ^*=-2\sum_{ij\in E(G)}\Ree K_{ij}
 \le2\sum_{ij\in E(G)}\sqrt{A_iA_j}
 \le2|E(G)|,
\]
where each sum is over unordered edges. But $\Lambda_p(A)=t^{-2\sum p_ix_i}\to\infty$, excluding every positive $c$.

Finally choose an extreme point of the compact polytope of nonnegative edge weights with degree vector $p$. If its positive support contained more than the rank of the unsigned incidence matrix, a nonzero kernel direction supported there could be perturbed in both signs, contradicting extremality. The rank is at most $n$.
\end{proof}

The spectral bound lies in $(1,2]$. It equals 2 if and only if the positive support has a bipartite component. Indeed, equality at the least adjacency eigenvalue $-1$ is equivalent to
\[
 \sum_{i<j}a_{ij}\left(x_i/\sqrt{d_i}+x_j/\sqrt{d_j}\right)^2=0,
\]
which requires a nonzero sign-alternating assignment on a connected component.

\section{Sharp budgets and sparse regular graphs}
\label{sec:frontiers}

For a fixed $p$, let $c_p(\beta)$ denote the largest universal coefficient in \eqref{eq:graph-target} for the complete graph, with the additional full block bound $K\le\beta D$, $D=\diag(A_i)$.

\begin{theorem}[Sharp correction--budget frontier]\label{thm:frontier}
Let $m=|\operatorname{supp}p|$. For $m\ge2$ and $1\le\beta\le m/(m-1)$,
\begin{equation}
 \boxed{\quad c_p(\beta)=\Gamma(p)(\beta-1).\quad}
 \label{eq:weighted-frontier}
\end{equation}
For every $\beta>1$, any universal coefficient satisfies $c_p(\beta)\le\Gamma(p)(\beta-1)$. If $m=1$, then $\Gamma(p)=0$ and $c_p(\beta)=0$ for every $\beta\ge1$. For equal weights and all $\beta\ge1$,
\begin{equation}
 \boxed{\quad c_{(1/n,\ldots,1/n)}(\beta)
 =n\min\{1,(n-1)(\beta-1)\}.\quad}
 \label{eq:uniform-frontier}
\end{equation}
In particular, $n/(n-1)$ is the smallest budget for the full correction $n\Lambda(A)$.
\end{theorem}

\phantomsection\label{proof:thm:frontier}
\begin{proof}
If $K\le\beta D$ and $\beta>1$, the matrix
\[
 P=\frac{\beta D-K}{\beta-1}
\]
is positive, has diagonal $A_i$, and satisfies
\[
 JPJ^*\ge S+\frac{c}{\beta-1}\Lambda_p(A).
\]
Sharpness in Theorem~\ref{thm:root}, or its scalar capacity proof, gives $c\le\Gamma(p)(\beta-1)$.

Conversely, apply Theorem~\ref{thm:root} only to the $m$ positive-weight arguments and write $D_+$ for their block diagonal. Their positive completion satisfies $P_+\le mD_+$ by \eqref{eq:universal-block}. Hence
\[
 K_{0,+}=\frac{mD_+-P_+}{m-1}
\]
has the required active diagonal and budget $m/(m-1)$. Add the zero-weight marginal blocks independently to obtain $K_0$ on all indices. Its sum is at most $S-\Gamma(p)\Lambda_p(A)/(m-1)$. For $t=(m-1)(\beta-1)\in[0,1]$, the completion $(1-t)D+tK_0$ proves \eqref{eq:weighted-frontier}. At $\beta=1$, $K\le D$ and equality of diagonals force $K=D$. The case $m=1$ follows from $\Gamma(p)=0$ and the upper bound for $\beta>1$.

For equal weights, $\Gamma(p)=n(n-1)$. The initial interval reaches coefficient $n$, which remains attainable for larger $\beta$. The scalar tuple $A_i=1$ forces $c\le n$, proving \eqref{eq:uniform-frontier}. Budgets below 1 are impossible even from the diagonal condition.
\end{proof}

\begin{remark}[An endpoint obstruction for nonuniform weights]
The initial frontier in \eqref{eq:weighted-frontier} need not continue linearly until it reaches $e^{H(p)}$. Attaining that full coefficient forces
\begin{equation}
 \beta\ge\frac1{1-\max_i p_i}.
 \label{eq:weight-obstruction}
\end{equation}
Indeed, take scalar $A_i=p_i$ on the positive support and normalize $C=P^{-1/2}KP^{-1/2}$. The full sum correction forces $C v=0$ for the unit vector $v=(\sqrt{p_i})$, while $C_{ii}=1$ and $C\le\beta I$. Therefore $C\le\beta(I-vv^*)$, and each diagonal gives $1\le\beta(1-p_i)$. For $p=(1/2,1/4,1/4)$, one has $\Gamma(p)=4$ and $e^{H(p)}=2\sqrt2$. The full correction requires budget 2, which a star supports; the two upper bounds $c\le e^{H(p)}$ and $c\le\Gamma(p)(\beta-1)$ alone do not give the remaining frontier.
\end{remark}

\begin{theorem}[Bipartite frontier]\label{thm:bipartite}
Let $G$ be bipartite and let $p$ satisfy the edge midpoint condition. For every $\beta\ge1$, the largest universal graph-supported coefficient is
\begin{equation}
 c_{G,p}(\beta)=e^{H(p)}\min\{1,\beta-1\}.
 \label{eq:bipartite-frontier}
\end{equation}
\end{theorem}

\phantomsection\label{proof:thm:bipartite}
\begin{proof}
The degree completion has budget 2. Mixing it with $D$ proves attainability for $1\le\beta\le2$, and the same completion works for larger budgets. For the upper bound use scalar $A_i=p_i$ on the positive support and set $C=P^{-1/2}KP^{-1/2}$. Its diagonal is 1. If $J_\pm$ has signs $+1,-1$ on the two parts, the graph zeros give
\[
 J_\pm C J_\pm=2I-C.
\]
Thus $C\le\beta I$ implies $C\ge(2-\beta)I$. With $v=(\sqrt{p_i})$, the sum constraint gives
\[
 1-ce^{-H(p)}\ge v^*Cv\ge2-\beta.
\]
Hence $c\le(\beta-1)e^{H(p)}$. Positivity also gives $c\le e^{H(p)}$.
\end{proof}

\begin{corollary}[Sparse regular supports]\label{cor:regular}
Let $G$ be an $r$-regular graph on $n$ vertices, with adjacency matrix $A_G$. There is a completion with at most $nr/2$ interacting block pairs, full correction $n\Lambda(A)$, and
\begin{equation}
 K\le\left(1-\frac{\lambda_{\min}(A_G)}r\right)D.
 \label{eq:regular}
\end{equation}
In particular, $\lambda_{\min}(A_G)\ge-\varepsilon r$ gives budget $1+\varepsilon$. A connected nonbipartite graph satisfying the Ramanujan eigenvalue bound gives $\varepsilon=2\sqrt{r-1}/r$.
\end{corollary}

\begin{proof}
Use uniform $p_i=1/n$ and $q_{ij}=1/(nr)$ on each edge in Theorem~\ref{thm:graph}. The normalized adjacency matrix is $A_G/r$.
\end{proof}

All these bounds are simultaneous bounds on one block matrix. If $K_{ij}=T_iT_j^*$ and $L_i$ are arbitrary bounded maps into a common Hilbert space, then
\begin{equation}
 \left(\sum_iL_iT_i\right)\left(\sum_iL_iT_i\right)^*
 \le\beta\sum_iL_iA_iL_i^*.
 \label{eq:all-output}
\end{equation}
The construction does not have to be repeated when the $L_i$ change.

\section{Approximate witnesses in unital C*-algebras}
\label{sec:cstar}

\begin{theorem}\label{thm:cstar}
Let $\A$ be a unital C*-algebra and let $A_i\in\A$ be positive invertible. For every $\varepsilon>0$, there is $Z\in M_n(\A)_+$ with diagonal $A_i$ and
\begin{equation}
 \Psi_a(Z)\ge\kappa(a,p)\Lambda_p(A)-\varepsilon1.
 \label{eq:cstar-epsilon}
\end{equation}
The corresponding Schur--Laplacian construction retains its graph zeros and its spectral block bound. If $\kappa(a,p)>0$, any prescribed fixed multiplicative loss in the correction can replace the additive error. In $\A^{**}$ the inequality holds without error, by Theorem~\ref{thm:master}.
\end{theorem}

\phantomsection\label{proof:thm:cstar}
\begin{proof}
The mean belongs to $\A$ by \cite{LawsonCstar}. Normalize a bidual witness by $\diag(A_i^{-1/2})$, giving a positive correlation matrix $C\in M_n(\A^{**})$ with diagonal 1. In the universal representation, Kaplansky's density theorem gives uniformly bounded self-adjoint $B_\alpha\in M_n(\A)$ converging strongly to $C^{1/2}$. Fix $\eta>0$ and set
\[
 Y_\alpha=B_\alpha^2+\eta I_n,\qquad
 E_\alpha=\diag((Y_\alpha)_{ii}^{-1/2}),\qquad
 C_\alpha=E_\alpha Y_\alpha E_\alpha.
\]
These matrices are positive and have diagonal 1. Strong continuity of functional calculus on a common interval bounded below by $\eta$ gives
$C_\alpha\to(C+\eta I_n)/(1+\eta)$ strongly. Letting $\eta\downarrow0$ and undoing the normalization proves ultraweak density of the algebra-internal completion set in the bidual completion set.

If \eqref{eq:cstar-epsilon} were impossible, the convex set of differences $\Psi_a(Z)-\kappa(a,p)\Lambda_p(A)$ would be disjoint from the open cone $\{x=x^*:x>-\varepsilon1\}$. Separation gives a nonzero positive $f\in\A^*$ with
\[
 f(\Psi_a(Z)-\kappa(a,p)\Lambda_p(A))\le-\varepsilon f(1)<0
\]
for every algebra-internal completion. Its normal extension to $\A^{**}$ contradicts the density statement and the bidual witness. The Schur bounds are preserved because the construction keeps positivity and the diagonal. A positive scalar lower bound on $\Lambda_p(A)$ absorbs a sufficiently small $\varepsilon$ into any fixed multiplicative loss.
\end{proof}

In a von Neumann algebra the coefficient is attained; in a C*-algebra the theorem gives witnesses for every positive error.

\section{Spherical generators and convex order}
\label{sec:probability}

Let $U$ be an integrable spherically symmetric random vector in $\R^N$, meaning that its law is invariant under every orthogonal transformation. For any PSD matrix $A$ of rank at most $N$, the law of $RU$, where $RR^*=A$, depends only on $A$ and the law of $U$. We call $A$ its scatter matrix. When $\operatorname{Cov}(U)=I_N$, it is also the covariance matrix.

\begin{lemma}[Contractions and spherical convex order]\label{lem:spherical}
If $T,S:\R^N\to\R^d$ satisfy $TT^*\le SS^*$, then $TU\cx SU$.
\end{lemma}

\begin{proof}
Douglas factorization gives a contraction $C$ with $T=SC$. Write $C=V\diag(s_j)W^*$ with $0\le s_j\le1$. Choose independent signs $\epsilon_j$ with $\E\epsilon_j=s_j$, and let
\[
 O=V\diag(\epsilon_j)W^*.
\]
Then $O$ is orthogonal and $\E O=C$. Take $O$ independent of $U$. Orthogonal invariance gives $SOU\stackrel{d}=SU$, while
\[
 \E[SOU\mid U]=SCU=TU.
\]
Conditional Jensen proves the claim for every convex test function with defined expectations. The construction is a martingale coupling.
\end{proof}

\begin{theorem}\label{thm:spherical}
Let $K$ be a finite-dimensional completion from the preceding theorems, with diagonal $A_i$, sum bound $JKJ^*\le B$, and full block bound $K\le\beta D$. Suppose $N$ is at least both $\rank K$ and $\rank B$. Then the elliptical marginal laws with scatter $A_i$ and common spherical generator $U\in\R^N$ admit one coupling $X_i$ such that
\[
 \sum_iX_i\cx R_BU,\qquad R_BR_B^*=B.
\]
For arbitrary linear maps $L_i$, the same coupling satisfies the corresponding convex-order bound with reference scatter $\beta\sum_iL_iA_iL_i^*$ whenever that scatter has rank at most $N$. Taking $N\ge\rank D$ is sufficient for all such linear maps simultaneously.
\end{theorem}

\phantomsection\label{proof:thm:spherical}
\begin{proof}
Factor $K_{ij}=T_iT_j^*$ with $N$ columns after padding by zero columns, and put $X_i=T_iU$. The sum scatter is at most $B$, so Lemma~\ref{lem:spherical} proves the first bound. Equation~\eqref{eq:all-output} proves the scatter bound for every family $L_i$, and the same lemma gives its convex-order interpretation. Since $K\le\beta D$, $\rank K\le\rank D$; every output reference scatter has rank at most $\rank D$.
\end{proof}

This includes a scaled uniform distribution on a sphere. Its projections have bounded support, so nondegenerate examples are outside the class of Gaussian scale mixtures. The common ambient-dimension condition is necessary for this construction: the specified elliptical marginals must admit the chosen $N$-dimensional spherical generator. Only a first moment is required for convex order.

For Gaussian marginals, every PSD block completion is a covariance matrix, and Loewner comparison of centered Gaussian covariances gives convex order by adding an independent centered Gaussian increment. Graph zeros give independence between connected components. The same Gaussian statement holds on a separable Hilbert space when the $A_i$ are trace class: $K\le\beta D$ makes the joint covariance trace class. For general spherical generators, graph zeros imply zero cross covariance when second moments exist; they do not imply independence.

\section{A question on equal weights}
\label{sec:open}

Let $\Lambda(A)$ be the Karcher mean for equal weights, let $S=\sum_iA_i$, and let $X$ be the solution of $X=\sum_iX\#A_i$, so that $X=n^2P_{1/2}(A)$.

\begin{question}\label{question:uniform}
Is $S+n(n-1)\Lambda(A)\le X$ for all positive definite $A_1,\dots,A_n$?
\end{question}

For $n=2$ this is an equality by Theorem~\ref{thm:canonical}(iii), and for commuting matrices it is Maclaurin's inequality for $\sqrt{A_1},\dots,\sqrt{A_n}$. A positive answer would have two consequences. The explicit block matrix \eqref{eq:canonical-intro}, whose block sum is $X$, would be a completion with the sharp constant $n(n-1)$, whereas the completion in Theorem~\ref{thm:master} is found by separation. And the norm could be taken outside the sum in \eqref{eq:intro-norms}; in fact this is an equivalent form of the question.

\begin{proposition}\label{prop:uniform}
For fixed $n$ the following are equivalent:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $S+n(n-1)\Lambda(A)\le X$ for all $n$-tuples of positive definite matrices;
\item $\bigl|\!\bigl|\!\bigl|(S+n(n-1)\Lambda(A))^{1/2}\bigr|\!\bigr|\!\bigr|\le\bigl|\!\bigl|\!\bigl|\sum_iA_i^{1/2}\bigr|\!\bigr|\!\bigr|$ for all such tuples and every unitarily invariant norm;
\item the inequality in (b) for the operator norm.
\end{enumerate}
\end{proposition}
\begin{proof}
If (a) holds, then $\lambda(S+n(n-1)\Lambda(A))^{1/2}\le\lambda(X)^{1/2}\prec_w\lambda(\sum_iA_i^{1/2})$ by Theorem~\ref{thm:canonical}(ii), which is (b). Suppose that (c) holds, and put $B_i=X^{-1/2}A_iX^{-1/2}$. The equation for $X$ becomes $\sum_iB_i^{1/2}=1$, so (c) gives $\sum_iB_i+n(n-1)\Lambda(B)\le1$. Congruence by $X^{1/2}$ is (a).
\end{proof}

For general weights the corresponding inequality with $\Gamma(p)$ and $\Lambda_p(A)$ is false: by the same argument it would imply the norm inequality excluded in Proposition~\ref{prop:norm-position}.

\end{document}